\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1.08in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern,microtype}
\usepackage{needspace,booktabs,enumitem,xcolor,tikz,fancyhdr}
\usepackage[colorlinks=true,linkcolor=tealref,citecolor=tealref,urlcolor=tealref,
 pdfauthor={Da Wu},pdftitle={Entropy of Quantum Surfaces Beyond the Disk}]{hyperref}
\definecolor{tealref}{HTML}{006460}
\definecolor{umber}{HTML}{A34119}
\definecolor{slate}{HTML}{435468}
\definecolor{ink}{HTML}{152536}
\definecolor{mist}{HTML}{F0F3F7}
\definecolor{mint}{HTML}{E1F2EC}
\definecolor{sand}{HTML}{FCECE1}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\HH}{\mathbb H}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\dmu}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\Law}{\mathcal L}

\newcommand{\KL}{D_{\mathrm{KL}}}

\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sg}{\mathcal S}
\newcommand{\dg}{d_\gamma}
\newcommand{\DD}{\mathbb D}

\newcommand{\zz}{\mathbb C}

\newcommand{\proofidea}{\par\smallskip\noindent\textbf{Proof idea.}\ }
\newcommand{\impact}{\par\smallskip\noindent\textbf{Consequence.}\ }
\newcommand{\figfont}{\sffamily\small}
\title{\bfseries Entropy of Quantum Surfaces Beyond the Disk}
\author{Da Wu}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How much of a Liouville quantum surface can one recover from its boundary lengths and area? On a fixed annulus we prove that the entropy costs of finitely many distinct concentric cuts and one radial cut have a joint law equivalent to Lebesgue measure on the positive orthant, even given the area and the boundary length measures. A convex range theorem gives related laws for polygonal cuts and closed surfaces. On thin disks of weight $\gamma^2-2$, $2<\gamma^2<4$, we couple the ranked bead areas at fixed duration and fixed perimeter. For every finite $n$, the $n$ largest beads together carry a strictly smaller fraction of the total area at fixed perimeter. Shannon entropy and every finite-valued R\'enyi entropy of the bead label increase strictly in this coupling. A half-moment estimate yields the bulk entropy decomposition throughout this range. We also construct a spherical correction, prove an obstruction to deterministic centering on cones and wedges, and identify distinct logarithmic thresholds for normalization and finite relative entropy of a boundary pair.
\end{abstract}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\figfont]
\begin{scope}[shift={(1.72,0)}]
\filldraw[fill=mint,draw=slate,thick] (0,0) circle (1.12);
\filldraw[fill=white,draw=slate,thick] (0,0) circle (.34);
\draw[umber,very thick] (0,0) circle (.69);
\draw[tealref,dashed,very thick] (.34,0)--(1.12,0);
\node at (0,-1.51) {Annulus};
\end{scope}
\begin{scope}[shift={(5.55,0)}]
\filldraw[fill=mist,draw=slate,thick] (0,0) circle (1.12);
\draw[very thick,tealref,dashed] (-.792,-.792)--(.792,.792);
\draw[very thick,umber] (-.792,.792)--(.792,-.792);
\foreach \t in {45,135,225,315}{\fill (\t:1.12) circle (.05);}
\node at (0,-1.51) {Four marks};
\end{scope}
\begin{scope}[shift={(9.92,0)}]
\foreach \x/\r/\c in {-1.66/.11/mist,-1.26/.29/mint,-.24/.73/sand,.71/.22/mist,1.34/.41/mint}
{\filldraw[fill=\c,draw=slate,thick] (\x,0) circle (\r);}
\node[umber] at (-.24,0) {$\bullet$};
\node at (0,-1.51) {Thin disk};
\end{scope}
\end{tikzpicture}
\caption{Three observations of quantum area. In each of the first two drawings the cuts are evaluated separately in the same field. In the third an area sample selects a bead. Only a finite part of the bead chain is drawn. Euclidean sizes are schematic.}\label{fig:guide}
\end{figure}

\clearpage
\tableofcontents
\clearpage
\section{Introduction}\label{sec:intro}
Cut an annulus halfway across its modulus. How much does the entropy change? For a point uniform in logarithmic height the mean logarithmic loss of conformal radius is $\log 2$. One might try to replace this average by the same number after specifying the quantum area and both boundary lengths. In fact even the entire boundary length measures and both resulting areas leave every positive interval of costs possible.

There is a different question for a surface already divided into pieces. If one fixes its perimeter, does a typical point see more of the surface in a single piece, or less? On a thin quantum disk the answer holds simultaneously for the largest piece, the largest two pieces, and every finite collection of leading ranks. These two questions involve different operations on the same entropy identity. Cutting changes the reference used to measure the field. Sampling a piece reveals a discrete label.

\subsection{Area, Charge and the Cost of a Cut}
A Liouville quantum gravity (LQG) surface is described in conformal charts by a generalized function $h$, with the coordinate change below. The fields we use are built from the Gaussian free field (GFF), the centered Gaussian distribution with covariance given by the Green kernel, normalized to have interior logarithmic singularity of coefficient one. For free boundary conditions or a closed surface the gradient energy defines the field modulo constants. A pin is a linear average set equal to zero. Logarithmic insertions and an additive mode specify the law further. Quantum area is the subcritical Gaussian multiplicative chaos (GMC) of the field. It is a locally finite positive measure with full support. Boundary length is its one-dimensional counterpart on free arcs, with half the coupling. We specify finiteness up to the boundary separately. See \cite{DMS,RV,SS} for this construction.

Let $0<\gamma<2$, $\kappa=\gamma^2$, $Q=2/\gamma+\gamma/2$,
$F(t)=Qt-t^2/2-2$ and $\dg=\gamma F'(\gamma)=2-\gamma^2/2$. All logarithms are natural. In a conformal chart use power-normalized chaos
$M_t^h=\lim_{\epsilon\downarrow0}\epsilon^{t^2/2}e^{t h_\epsilon}\dd^2z$
with interior circle averages. Background terms are included in $h$. For $\psi:\widetilde D\to D$, $\tilde h=h\circ\psi+Q\log|\psi'|$, the scaling rule is
$M_t^{\tilde h}=|\psi'|^{F(t)}\psi^*M_t^h$ by the ordinary GMC coordinate rule at $t$ and a continuous shift \cite{SS}. Keep $Q$ fixed throughout.

On a hyperbolic Riemann surface $D$ write $r_D$ for the modulus of the derivative at zero of a holomorphic universal covering by $\DD$ centered at the point in question. This is twice the inverse curvature $-1$ density. In particular $r_\DD(z)=1-|z|^2$. The transformation of $r_D$ cancels the preceding power, as in the disk mass of \cite[Theorem 6.1]{HL}. Set
\begin{equation}\label{def}
 B_D(q)=\int_D r_D^{F(\gamma q)}\dd M_{\gamma q}^h,\quad
 A=B_D(1),\quad P=M_\gamma^h/A,\qquad
 \sg_D=\sg[B_D]=\log A-B_D'(1)/A .
\end{equation}
We use analytic modifications on a neighborhood of one determined by countably many real values. Thus measurability and the coordinate rule for a prescribed chart change need only be checked on those values. A constant field shift multiplies $B_D(q)$ by $e^{\gamma cq}$, which cancels in $\sg_D$. We allow either sign for this derivative functional.

To see why we call this entropy, consider $B(q)=\sum_i w_i^q$ for finitely many positive weights. Then
\[
 \sg[B]=-\left.\frac{\dmu}{\dmu q}\log\frac{B(q)}{B(1)^q}\right|_{q=1}
       =-\sum_i p_i\log p_i,\qquad p_i=w_i/B(1).
\]
For a field we take this derivative of the conformally corrected mass. It depends on the family around one. The discrete term returns when we partition the surface.

For a seam of zero quantum area with components $U$, let $\tau=\log(r_D/r_U)$ in each component. Schwarz--Pick gives $\tau\ge0$. Whenever differentiation below is justified, $B_*=\sum_U B_U$ satisfies
\begin{equation}\label{cut}
 \sg[B_*]-\sg_D=H(p)+\sum_U p_U\sg_U-\sg_D=\dg P(\tau),
 \qquad p_U=P(U),\quad H(p)=-\sum_U p_U\log p_U .
\end{equation}
Indeed $B_*$ inserts $e^{-F(\gamma q)\tau}$ in \eqref{def}, and the sum rule follows by expanding the logarithms. We use the restricted field in every component. No statement about conditional independence of the pieces is required. Two successive restrictions add their logarithmic losses at each point.

We call $\dg P(\tau)$ the \emph{cut cost}. It measures the change in the pooled entropy when each piece uses its own covering radius. The Shannon term $H(p)$ measures the uncertainty in the component containing a point of law $P$. For example a radial slit on an annulus has zero label entropy and strictly positive cut cost. The derivative in \eqref{def} does not require a density of quantum area with respect to planar area.

\subsection{What Boundary Data Determine}
In the cylinder $D=(0,T)\times(\R/2\pi\mathbb Z)$, $0<T<\infty$, take the free GFF pinned to have zero average on the two ends together, plus a deterministic smooth function up to both ends. Write $\Lambda_\partial$ for the two boundary length measures in this chart. Circles are at heights $s=aT$ with $0<a<1$. A radial cut has fixed angular coordinate. The loss $\tau_j$ always refers to the $j$th cut made alone in $D$.

\begin{theorem}[Conditional Cut Costs]\label{maincuts}
For any prescribed finite list of distinct heights, with or without one radial cut, the entropies in \eqref{cut} exist almost surely for every subcollection and its refinement. Given $(\Lambda_\partial,A)$, the conditional law of $(\dg P(\tau_j))_{1\le j\le k}$ is equivalent to Lebesgue measure on $(0,\infty)^k$ almost surely. For one circle we can also specify the two areas on either side, retaining the same conclusion.
\end{theorem}
\proofidea Proposition~\ref{free} controls the derivative at the old boundary and at the ends of a new slit. Theorem~\ref{cone} identifies a conditional law by the convex cone generated by its tests. A smooth shift in the interior changes the area while preserving the boundary data. Approaching the old boundary and each new seam separately gives every coordinate direction.
\impact Even an observer knowing the other costs and the boundary data cannot tell in which of two prescribed positive intervals the last cost will lie. Equivalence to volume is stronger than full support. It also rules out a singular component. The range can shrink when additional areas are specified, as the two-circle example after Corollary~\ref{twoareas} shows.

\subsection{Which Beads Carry the Area?}
Put $2<\kappa=\gamma^2<4$ and $\alpha=4/\kappa-1$, $\delta=\alpha/2$. A thin disk of weight $\kappa-2$ is a chain of ordinary disks called beads. At fixed duration the beads form a Poisson process in the time interval of that duration. To fix perimeter one first integrates over duration against Lebesgue measure, then disintegrates by total boundary length. Section~\ref{beadsec} specifies the laws, including the choice of version at every positive perimeter. Write $p_i$ for the bead areas divided by total area, ranked in decreasing order.

\Needspace{11\baselineskip}
\begin{theorem}[Perimeter and Duration]\label{mainbeads}
There is a coupling of the ranked shares $p$ at any fixed positive duration and $q$ at any fixed positive perimeter such that, almost surely,
\[
 \frac{q_{i+1}}{p_{i+1}}>\frac{q_i}{p_i}\quad(i\ge1),
 \qquad \sum_{i=1}^n q_i<\sum_{i=1}^n p_i\quad(n\ge1).
\]
In particular $H_r(q)>H_r(p)$ simultaneously for all R\'enyi orders $\delta<r\le\infty$, including Shannon entropy at $r=1$. Each entropy has finite mean under both laws. Under either law the sum of the analytic bead mass functions gives $\sg_{\rm beads}=H_1(p)+\sum_i p_i\sg_i$, with the corresponding shares and absolute convergence.
\end{theorem}
\proofidea A perimeter constraint biases the duration-one configuration by a negative power of total length. Lemma~\ref{tilt} represents this bias as a mixture of exponential tilts. We match Poisson jumps by inverse tails and compare the slopes of the two inverse functions on logarithmic axes in Lemma~\ref{inverse}. A separate estimate, Lemma~\ref{half}, uses part of the normalizing length on the same scale as a marked area contribution. This yields summability even as $\kappa$ approaches two from above.
\impact The most likely bead becomes less likely, and for every $n\ge2$ the conditional mean number of beads visited by $n$ independent area samples increases. Theorem~\ref{beads} gives an integral for the mean Shannon increase. Proposition~\ref{major} embeds the comparison into a monotone family of laws. Only the label entropy is ordered. The internal entropies of the beads also enter the bulk derivative.

\subsection{Compact and Infinite Surfaces}
Write $g=\lambda^2|dz|^2$ and let $H_g$ be \eqref{def} with $r_D$ replaced by $\lambda^{-1}$. The chart field stays fixed when comparing auxiliary metrics. For a unit round sphere let $\Delta_g$ be half the chordal distance. For cones and thick wedges with ends at zero and infinity, put $R_s=\max\{r:\bar h_r+Q\log r=s\}$ using the average on the circle or semicircle of radius $r$ about zero.

\begin{theorem}[Choice of Reference]\label{mainref}
On a fixed closed Riemann surface use a mean-pinned GFF with smooth background and finitely many distinct insertions of strengths $a_j<Q$ as in Proposition~\ref{compact}. On a torus or in higher genus, $H_g$ for the unit-area flat or curvature $-1$ metric, respectively, is intrinsic. On the sphere the intrinsic expression is
\[
 H_g-\dg\iint\log\Delta_g(z,w)\dd P(z)\dd P(w).
\]
For an $a$-quantum cone or thick $a$-quantum wedge, $a<Q$, the entropy $Z_s$ of the window $|z|<R_s$ with its own covering radius is finite for each fixed $s$ and stationary in finite-dimensional law. No deterministic centering of $Z_n$ yields a finite limit in probability as $n\to\infty$.
\end{theorem}
\proofidea Proposition~\ref{compact} pairs the one-point metric change with the two-point transformation of chordal distance. For the windows, the scale invariance of \cite{DMS} gives stationarity. Two disjointly supported perturbations in the region between levels rule out a constant increment in Theorem~\ref{windowthm}.
\impact The same derivative prescription permits comparison across markings on a fixed compact surface. On the infinite surfaces even a sequence of centered intrinsic windows retains fluctuations. An exhaustion by these windows cannot by itself define a finite total entropy.

\subsection{A Boundary Test at the Logarithmic Threshold}
Consider the free field on the half-plane pinned by its unit semicircle. For $\gamma=1$ let $m$ be its boundary length multiplied by $(1\vee|x|)^{-3/2}$ and normalized on a fixed nondegenerate compact interval or the whole line. For $d=|x-y|/L_0$ with $0<L_0<\infty$, weight $m^{\otimes2}$ by $d^{-1/2}[\log(e+1/d)]^\zeta$.

\begin{theorem}[Normalization and Information]\label{mainpair}
Almost surely this prescription gives a probability after normalization precisely for $\zeta<-1/2$. Its relative entropy with respect to $m^{\otimes2}$ is finite precisely for $\zeta<-3/2$.
\end{theorem}
\proofidea At this boundary charge the square of the smoothed chaos sees a critical real field. Theorem~\ref{endpoint} gives the sharp logarithmic Fourier test, including equality, by a common barrier and a lower estimate in probability. Theorem~\ref{pair} converts this to a two-point energy and treats infinity.
\impact At $\zeta=-1$ a pair can be sampled but its mean log likelihood ratio is infinite. At $\zeta=-2$ that mean is finite while the variance is infinite. Appendix~\ref{pairsec} gives the criterion for every positive absolute moment of the log likelihood. The boundary experiment does not use the bulk derivative.

\subsection{Relation to Earlier Work and Reading Guide}
The charge-dependent conformal correction in \eqref{def} occurs in Holden and Lehmkuehler's proof of the conformal loop ensemble (CLE) nesting transform \cite[Theorem 6.1]{HL}. For an ordinary disk, \cite{Disk} studies its derivative through nested loops. Here the local boundary argument uses Jego's analytic estimates \cite{Jego}, with a separate control on sets of small area. R\'emy \cite{Remy} and Ang, R\'emy and Sun \cite{Ann} study annuli and boundary-length transforms. We ask what information about interior cuts remains after boundary observation. The spherical expression has substantial overlap with the derivative and Green terms in quantum Mabuchi energy \cite{LRV}. Section~\ref{closed} gives the precise algebraic comparison.

The bead construction is due to Ang, Holden and Sun \cite{AHS}. Stable jumps, Poisson--Kingman tilting and the mean entropy of Poisson--Dirichlet laws are classical \cite{Pitman,Archer}. For a different comparison, Dong, Goldschmidt and Martin \cite{DGM} fragment a Poisson--Dirichlet partition to change its second parameter by one. Here the bias uses length while the ranked variable is area. Conditional on a tilt parameter the resulting process has the mark-dependent intensity \eqref{rho}. We use the inverse-tail representation of Poisson jumps \cite{FK}. The strict comparison of normalized ranks is the additional step.

The author's work on conformal welding \cite{Wu,Thesis} studies boundary marking for Schramm--Loewner evolution (SLE) bubbles. The boundary test here is motivated by the two-corner density in \cite{Triangle}. The present exponents lie outside the principal range of that paper. We study a specified probability experiment under a pinned field. The complex Fourier result concerns regularity of a distribution, and we never define Shannon entropy of a complex measure.

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}p{.21\linewidth}p{.32\linewidth}p{.38\linewidth}@{}}
\toprule
Setting & Data held fixed & Observable and proof\\
\midrule
Annulus & Modulus and boundary data & Interior costs, Sections~\ref{sec:ann}--\ref{sec:cone}\\
Quadrilateral & Four marks and one field & Diagonal comparison, Section~\ref{poly}\\
Closed surface & Conformal structure & Choice of metric, Section~\ref{closed}\\
Thin disk & Duration or perimeter & Ranked area shares, Section~\ref{beadsec}\\
Cone or wedge & Two ends and level rule & Window increments, Section~\ref{windows}\\
Boundary pair & Pinned field law & Logarithmic tests, Appendices~\ref{sob}--\ref{pairsec}\\
\bottomrule
\end{tabular}
\caption{The geometries and their different conditioning conventions. The proof of the ranked comparison can be read directly from Section~\ref{beadsec}.}\label{tab:guide}
\end{table}

\section{The Conditional Law of Cut Costs}\label{sec:ann}
Use $D=(0,T)\times(\R/2\pi\mathbb Z)$ in flat coordinates $(s,y)$, $0<T<\infty$, and $x=s/T$. This represents $e^{-T}<|z|<1$ by $z=e^{-s-iy}$. Take a free GFF normalized by zero mean on the union of the two end circles, plus a deterministic smooth background up to the ends. We use Dirichlet energy $(2\pi)^{-1}\int|\nabla h|^2$. Let $\Lambda$ be the two quantum lengths taken together, with boundary normalization $\epsilon^{\gamma^2/4}\exp(\gamma h_\epsilon/2)$ against boundary arclength using semicircles. These lengths are positive and finite by subcritical boundary chaos. The additive constant is fixed here. A cut $C_a$, $0<a<1$, is the full circle $x=a$. A radial cut is $y=y_0$ and leaves a connected rectangle.
\begin{theorem}\label{ann}
Fix distinct levels $a_1,\ldots,a_m$ and optionally one radial cut. Write $\tau_i$ for the losses of the individual cuts, $1\le i\le k$. Include the empty family as the case of no cut. The original and cut masses have analytic modifications around one. For $k=0$ the next statement concerns area alone. Formula \eqref{cut} holds for each of these cuts and their common refinement. For almost every value of $\Lambda$ under its own law,
\[
 \Law\big(A,P(\tau_1),\ldots,P(\tau_k)\mid\Lambda\big)
 \ \sim\ \mathrm{Leb}\big|_{(0,\infty)^{k+1}},
\]
where $\sim$ denotes mutual absolute continuity. The same equivalence holds with $\Lambda$ replaced by the pair $\Lambda_\partial$ of finite boundary length measures. For either choice, given these data and the total area, the costs have exactly the Lebesgue null sets on the positive orthant for almost every conditioning value.
\end{theorem}

The quantifiers concern arbitrary fixed finite lists. We impose no differentiability of the sample costs in the location of a moving cut. A loss for the common refinement is not included as an extra independent coordinate.

\subsection{The Deterministic Geometry}
The covering strip gives $r_D=(2T/\pi)\sin(\pi x)$. Mapping a substrip by an exponential gives
\begin{equation}\label{strip}
 e^{-\tau_a(x)}=
 \begin{cases}
 a\sin(\pi x/a)/\sin(\pi x),&x<a,\\
 (1-a)\sin(\pi(1-x)/(1-a))/\sin(\pi x),&x>a .
 \end{cases}
\end{equation}
At $a=1/2$ this is $|\cos(\pi x)|$. A point uniform in height has mean loss $\log 2$, by integrating the double-angle formula for $\log\sin$ on $(0,\pi/2)$. This calculation uses deterministic uniform height. Quantum area sampling gives $P(\tau_{1/2})$, a nonconstant quantity by Theorem~\ref{ann}. Concentric ratios at a fixed relative height do not see $T$. The Gaussian law still depends on $T$.

In any resulting rectangle the covering radius is comparable with distance to the sides by Koebe's theorem. For strips the same bound follows from the sine formula. At a regular point of a newly exposed seam only its own individual loss tends to infinity if the point avoids the other seams. At a point of the old boundary away from the radial cut, all individual losses tend to zero. For the rectangle this last assertion follows by sandwiching its radius between that of a tangent interior disk of fixed radius and that of the half-plane along the inward normal. Both are asymptotic to twice the distance. All losses are strictly positive off their seams by the equality case of Schwarz--Pick, since the inclusion omits the seam.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\figfont]
\fill[mint] (0,0) rectangle (2.35,2.45);
\fill[sand] (2.35,0) rectangle (4.7,2.45);
\draw[thick,slate] (0,0) rectangle (4.7,2.45);
\draw[umber,very thick] (2.35,0)--(2.35,2.45);
\draw[tealref,very thick,dashed] (0,.78)--(4.7,.78);
\node at (1.15,1.6) {$A_1$}; \node at (3.55,1.6) {$A_2$};
\foreach \x/\l in {0/0,2.35/{T/2},4.7/T}{\node[below] at (\x,0) {$\l$};}
\node[above] at (2.35,2.5) {Ends at $0$ and $T$};
\begin{scope}[shift={(6.5,0)},x=4.8cm,y=2.45cm]
\draw[->,slate] (0,0)--(1.07,0) node[right] {$x$};
\draw[->,slate] (0,0)--(0,1.13);
\draw[slate,dotted] (0,1)--(1,1);
\draw[umber,thick,dashed] (.5,0)--(.5,1);
\draw[tealref,very thick,domain=0:1,samples=101] plot (\x,{abs(cos(180*\x))});
\node[left] at (0,1) {$1$};
\foreach \x/\l in {0/0,.5/{1/2},1/1}{\node[below] at (\x,0) {$\l$};}
\node at (.5,.78) [fill=white,inner sep=2pt] {$r_U/r_D$};
\end{scope}
\end{tikzpicture}
\caption{The cylinder opened along an angular coordinate, with top and bottom identified. The solid line is the midpoint circle and the dashed line a separate radial cut. On the right the radius ratio for the circle alone tends to zero at the cut. Its negative logarithm is the loss.}\label{fig:cylinder}
\end{figure}

\section{Justification of the Derivative at a Free Boundary}
\begin{lemma}\label{thinlayer}
In a compact interior patch of a log-correlated Gaussian field with smooth covariance remainder let $E$ have planar area at most $\delta\le1$. Suppose $u_{t,b}$ is a deterministic bounded Borel test supported in $E$, analytic in sup norm and uniformly bounded by one in a fixed complex neighborhood of $(\gamma,0)$. On a smaller fixed polydisk,
\[
 \EE\sup_{t,b}\left|\int u_{t,b}\dd M_t\right|\le C\delta^\eta
\]
for some $\eta>0$. Smooth bounded deterministic backgrounds can be included. Constants may depend on the fixed patch and neighborhood.
\end{lemma}
\begin{proof}
Use a compactly contained open neighborhood of the patch. In the notation of \cite{Jego}, take dimension two, log coefficient one and a smooth covariance remainder there. For a complex test take real and imaginary parts. By \cite[Theorem 1.1 and (5.2)]{Jego} the $j$th Taylor coefficient of Wick chaos on a fixed bounded test $v$ has $L^1$ norm at most $C C_1^j\|v\|_\infty$. Conversion to the circle power normalization multiplies the test by the exponential of the smooth finite variance term times $t^2/2$. More explicitly, expand this modified test in $(t-\gamma,b)$ on a slightly smaller polydisk. Its coefficients $v_{ij}$ have sup norms bounded by $C R^{-i-j}$ for some $R>0$. The coefficient of degree $(n,j)$ of the integral is the sum over $i\le n$ of the Wick coefficient of order $n-i$ applied to $v_{ij}$. The resulting bound is uniform over all such tests, including restrictions by fixed indicators. Absolute summation in $L^1$ gives a holomorphic version with uniformly bounded expected supremum on a smaller polydisk. For fixed real $t$ subcritical uniqueness \cite{RV} identifies the Wick constructions on compact patches. The version agrees in $L^1$ with the tested positive chaos, by the convergent deterministic test expansion.

Write $Z(t,b)$ for the random integral. At real $t$ and complex $b$, $\EE|Z(t,b)|\le C\delta$ by the bounded first moment density. At complex $t$ the bound just obtained is $C$. For each fixed $b$ and any norm-one complex linear functional on $L^1$, apply the subharmonic maximum principle for the log modulus of its evaluation on $Z$ in the upper and lower half-disks centered at $\gamma$. The diameter has harmonic measure at least some $\eta>0$ throughout the concentric half-disks of half the radius, by continuity away from the two corners. This gives the bound $C\delta^\eta$ in $L^1$ by duality. Cauchy's integral on two circles then bounds the expected supremum on a still smaller polydisk by the same order. The case of area zero follows by arbitrary $\delta$.
\end{proof}

\begin{proposition}\label{free}
For the joint cut or any of its subcollections and any final component $U$, the following family has a holomorphic version near $(\gamma,0)$,
\[
 D_U(t,b)=\int_U r_D^{F(t)}(r_U/r_D)^b\dd M_t^h .
\]
In particular $M_\gamma^h(e^{a\tau})<\infty$ for some $a>0$ for each specified cut. The conclusion includes the case of no cut.
\end{proposition}
\begin{proof}
Use a finite partition in small flat charts. For an interior chart apply Lemma~\ref{thinlayer} to dyadic distances $\delta=2^{-j}$ to a seam, since the area of its $\delta$-collar is $O(\delta)$. On this layer $r_U/r_D\asymp\delta$. After pulling out $\delta^b$ the test is bounded on a common polydisk, so a small negative real part of $b$ is allowed. The complement of the collars costs a single compact estimate.

For a boundary chart we can prove almost sure statements in the upper half-plane pinned by the unit semicircle, on a smaller half-disk. Its local covariance is $-\log|z-w|-\log|z-\bar w|$. Here is the localization in detail. Repin the cylinder by a smooth average outside a larger half-disk. This changes the field by a finite random constant, harmless for analytic existence because it multiplies the family by $e^{tc}$. In the larger half-disk the orthogonal projection onto functions with zero trace on the artificial arc gives a mixed GFF independent of the complementary field. The latter is harmonic with zero normal derivative on the straight edge by testing against this energy subspace, so extends smoothly there by even reflection. This is the local version of the decomposition in \cite[Lemma 2.1]{Ann}. The half-plane with its pin outside the patch has the same mixed part in law. After conditioning on the complementary field, cut it off before the artificial arc. Its restriction is a Cameron--Martin shift of the mixed field. Both restricted field laws are therefore equivalent to that of the mixed field. This transfers almost sure statements computed from countably many real values. No moment bound after changing law is needed.

In this reference patch group heights comparable with $s=2^{-n}$ into $O(s^{-1})$ boxes of width $s$. For small $s$ the only possible seam here is radial. At a real center $z_0$ rescale by $c s$ with a fixed sufficiently large $c$ to put each box inside a common compact interior patch of the unit half-disk. The power-normalized measure pulls back in law to
\[
 (cs)^{2+t^2/2}e^{tG_s}M_t^*,\qquad G_s\sim N(0,2\log(1/(cs))),
\]
with independent reference chaos, by the displayed covariance. This holds jointly at countably many real parameters and hence for their analytic versions. The radius factor contributes $s^{F(t)}$ times a bounded analytic factor. In the rescaled box, where $r_U/r_D\asymp 2^{-j}$, the area is $O(2^{-j})$ for $j\ge0$, by the strip or rectangle comparison. After factoring out $2^{-jb}$ the remaining ratio power has bounded logarithm in its base. Lemma~\ref{thinlayer} bounds the expected supremum for layer $j$ by $C2^{-j(\eta-\sup|b|)}$ after restoring the factor. Take $\sup|b|<\eta/2$. Empty layers cost nothing. These estimates are uniform for extra deterministic analytic factors bounded on the starting polydisk. This includes boxes next to a cut endpoint.

Choose $1/2<p<\min(1,2/\gamma^2)$. At $t=\gamma$ the exponent of $s$ in the bound on the $p$th moment of the box supremum is, in the limit of a shrinking parameter disk,
\[
 (2+\gamma^2/2)p-\gamma^2p^2
 =1+\gamma^2(p-1/2)(2/\gamma^2-p)>1 .
\]
Indeed $2+t^2/2+F(t)=Qt$, and $|e^{tG_s}|$ is bounded by the sum at the two real endpoints. Jensen for the independent unit box supplies its $p$th moment. A sufficiently small fixed disk retains a strict margin above one. More precisely the expected sum of $p$th powers of the suprema in the reference patch is at most $C\sum_n 2^n2^{-n(1+\varepsilon)}$ for some $\varepsilon>0$, in addition to finitely many compact pieces. By subadditivity this also bounds the $p$th moment of the supremum of any partial sum. This moment assertion concerns the exact reflected kernel on the smaller half-disk. Only almost sure convergence is transferred to the cylinder. Finiteness of the sum of the $p$th powers implies absolute uniform convergence. This proves analyticity. For every prescribed real pair the same summation agrees with the original integral by countable additivity. The analytic version can be chosen measurably from a dense real grid by Taylor differences. All seams are null by the interior first moment estimate on compact exhaustions.
\end{proof}

In particular the original and pooled cut masses are the sums of $D_U(\gamma q,0)$ and $D_U(\gamma q,F(\gamma q))$. At $(\gamma,0)$ differentiation in $b$ integrates $-\tau$, justified by the negative $b$ moment. Indeed, choose one fixed sufficiently small $a>0$ with $(\gamma,-a)$ in the domain and intersect the almost sure identifications there and at a sequence of real $b$ tending to zero. For $|b|<a/2$ the real difference quotients are bounded by $C_a e^{a\tau}$. Thus the two total $q$ derivatives differ by $-\dg A P(\tau)$, while their values at one coincide. This proves \eqref{cut}, including a radial cut with $H=0$. For successive cuts use the same argument on the terminal components with the intermediate radius ratio inserted. Equivalently subtract the two formulas relative to $D$ and use the pointwise telescope. This proves the analytic assertions of Theorem~\ref{ann}.

\section{The Law of Several Integrals on One Surface}\label{sec:cone}

We give a general form of the argument. Besides identifying which values can occur, it distinguishes a measure with full support from one having exactly the null sets of volume. The distinction matters when one conditions on additional real data.

\begin{theorem}[Conditional Range of the Integrals]\label{cone}
Let $O$ be an open smooth second-countable manifold, $M$ an almost surely finite positive random measure of full support there and $\Lambda$ a random element of a standard Borel space. Fix $\gamma>0$. Assume that for every real $f\in C_c^\infty(O)$ the laws of $(\Lambda,e^{\gamma f}M)$ and $(\Lambda,M)$ are equivalent. Let $v:O\to\R^d$ be continuous with $\int |v|\dd M<\infty$ almost surely. Put
\[
 K=\overline{\operatorname{cone}}\{v(z):z\in O\},\qquad V=\operatorname{span} K ,
\]
where the cone consists of finite nonnegative linear combinations before closure. Then
\[
 \Law\left(\Lambda,\int v\dd M\right)
 \ \sim\ \Law(\Lambda)\otimes\mathrm{Leb}_V|_{\operatorname{ri}K}.
\]
Here $\operatorname{ri}$ is the interior relative to $V$, with counting measure in dimension zero.
\end{theorem}

\begin{proof}
Work in $V$ of dimension $d'$ and suppose $d'>0$. All measures are Borel. The finite integral is measurable by truncation, and belongs to $K$ by approximation. If on the relative boundary, a nonzero supporting linear functional nonnegative on $K$ would integrate to zero. By continuity and full support it would vanish on $v(O)$, a contradiction. This argument works sample by sample, including for uncountably many possible supports of separating hyperplanes.

Choose $d'$ points with linearly independent vectors, and disjoint relatively compact balls about them so small that every choice of one vector from the closed convex hull of the values in each ball is still independent. Fix nonnegative nonzero smooth bumps $f_j$ supported there. For deterministic $u\in C_c^\infty(O)$ consider
\[
 T_u(t)=\int v\exp\{\gamma(u+\textstyle\sum_{j=1}^{d'}t_j f_j)\}\dd M .
\]
Its $j$th derivative column is a positive multiple of a vector in the corresponding convex hull. Thus its Jacobian is invertible everywhere. By the inverse function theorem and a countable cover by inverse charts the image of a standard Gaussian law on $t$ is equivalent to volume on the open image. Mixing over $t$ gives a joint law with $\Lambda$ equivalent to the original one, since this is true for every fixed $t$. In particular a product-null set is null for the original pair.

For the converse choose a countable sup-norm dense family of smooth compactly supported $u$ in $C_0(O)$. For every admissible $M$ the open images for these $u$ cover $\operatorname{ri}K$. To prove this, fix $y$ there. The convex cone
\[
 K_M=\left\{\int v f\dd M:0\le f\in C_c^\infty(O)\right\}
\]
has closure $K$, since normalized bumps in shrinking neighborhoods approximate each $v(z)$ by full support. It contains $\operatorname{ri}K$ itself. Indeed surround any interior point by a small simplex in $K$ and approximate its vertices in $K_M$, preserving strict containment. Choose a smooth $r>0$ equal to one off a compact set with $\int |v|r\dd M$ arbitrarily small, by compact exhaustion with cutoffs. Then $y-\int v r\dd M\in K_M$, say it equals $\int v f\dd M$. For $u_*=\gamma^{-1}\log(r+f)$ we get $T_{u_*}(0)=y$. As a map of $(u,t)\in C_0(O)\times\R^{d'}$ the integral is continuously differentiable by the finite $|v|$ moment. The implicit function theorem keeps $y$ in the image for all $u$ sufficiently close to $u_*$. This proves the countable coverage.

If a joint Borel set is null for the original law, then it is null for each of these countably many Gaussian mixtures. By Fubini, for almost every sample the section at its $\Lambda$ has zero volume in every listed image, hence on all of $\operatorname{ri}K$. This gives the reverse implication. The field-dependent function $u_*$ served only to prove coverage. Quasi-invariance was used solely for deterministic shifts.
\end{proof}

\begin{corollary}[Area Averages]\label{hull}
For $v=(1,g)$ put $C_g=\overline{\operatorname{conv}}\,g(O)$. Under the hypotheses above, given $\Lambda$, the joint law of $A=M(O)$ and $P(g)$ for $P=M/A$ is equivalent almost surely to volume on
$(0,\infty)\times\operatorname{ri} C_g$, relative to the affine hull in the second factor. The same equivalence for $P(g)$ holds given both $\Lambda$ and $A$.
\end{corollary}
\begin{proof}
The section of $K$ at first coordinate one is exactly $\{1\}\times C_g$, by normalizing finite sums and taking limits. On positive first coordinate the map $(a,y)\mapsto(a,y/a)$ is a smooth bijection with smooth inverse in the respective affine coordinates. For clarity, replace each volume by an equivalent probability with strictly positive density, for instance a normalized Gaussian restriction in affine coordinates. If the joint density relative to a product $\mu\otimes\nu$ of probabilities is $w>0$ almost everywhere, its marginal density $\bar w(x)=\int w(x,y)\nu(\dd y)$ lies in $(0,\infty)$ for $\mu$-almost every $x$ by Fubini. Then $w(x,y)/\bar w(x)$ gives a version of the conditional density relative to $\nu$, positive almost everywhere on almost every fiber. This yields both conclusions, taking $x$ first to be $\Lambda$ and then $(\Lambda,A)$. In particular the exceptional set works for all Borel null sets at once.
\end{proof}

\subsection{Proof for the Annulus}
\begin{proof}[Completion of Theorem~\ref{ann}]
Remove the finitely many seams to obtain $O$ and take $g=(\tau_1,\ldots,\tau_k)$. Proposition~\ref{free} supplies integrability and the seams have zero mass. The measure has full support by local subcritical chaos. Every smooth compactly supported shift extends by zero to the whole cylinder, preserves the pin and the lengths, and gives an equivalent law by the Cameron--Martin theorem. The area multiplier is $e^{\gamma f}$ by regularization.

By the deterministic limits after \eqref{strip}, the closed cone for $(1,g)$ contains the first basis vector by approaching the old boundary. Approaching the $j$th seam alone and dividing by its diverging cost gives the corresponding other basis vector. Nonnegativity gives the reverse inclusion in the closed orthant. Apply Corollary~\ref{hull}. For the stronger assertion, take $\Lambda_\partial$ with values in the product of the spaces of finite measures on the two compact circles, with their weak Borel structures. These are standard Borel. Each fixed interior shift vanishes in a collar of both ends, hence leaves the regularized boundary measures unchanged for all sufficiently small radii. Passing to their limits gives joint quasi-invariance with the area measure. The probability-one event for this argument may depend on the fixed shift, which suffices in Theorem~\ref{cone}. Multiplication by the positive constant $\dg$ preserves the volume class. This establishes the claimed conditional law.
\end{proof}

\begin{corollary}[The Two Areas Can Also Be Specified]\label{twoareas}
For one circle and optionally one radial cut, conditional on the old boundary measure and both subannulus areas, the vector of individual costs still has exactly the null sets of volume on the open positive orthant, for almost every conditioning value.
\end{corollary}
\begin{proof}
Replace the first coordinate of $(1,g)$ by two indicators of the open subannuli. These are continuous on $O$. Each subannulus has access to an old boundary arc, yielding its own basis vector. The cost directions are unchanged. Apply Theorem~\ref{cone} and divide by the sum of the two specified areas.
\end{proof}

This completes Theorem~\ref{maincuts}, since there are finitely many subcollections. There is a limitation to this example. With cuts at $a<b$ the middle subannulus touches neither old end. If it has mass fraction $p$, then
\[
 P(\tau_a)\ge p\inf_{a<x\le b}\tau_a(x)>0
\]
for fixed $p>0$ by \eqref{strip}. The joint cone with all three area coordinates therefore excludes an open set. Conditioning on a complete vector of areas can change the possible range.

\par\medskip\noindent\textbf{Other normalizations.}
The conclusion persists under strictly positive integrable reweightings, with the new law of lengths. Under arbitrary absolutely continuous tilts the upper absolute continuity remains. Adding an independent real constant shifts both lengths by the same positive factor and multiplies area by its square. Conditional on the constant the proof applies, and mixing gives the same product null sets by Fubini. One may also normalize the first length to one, replacing the second by the ratio. Indeed the original conditioned area is rescaled by a known factor and the losses are unchanged. Mix the resulting equivalent laws over the first length given the ratio. For Lebesgue measure on the additive constant use bounded intervals first and localize the length variables. The marginal of the two lengths is then sigma-finite, since the mass for the first length in $[a,b]$ is $(2/\gamma)\log(b/a)$ for $0<a<b$.

R\'emy \cite{Remy} constructs annular LQG. Ang, R\'emy and Sun \cite[Definition 2.2 and Theorem 3.1]{Ann} specify the additive mode and study transforms of boundary lengths. The observable here is a vector of interior radius costs at specified levels. The same conditional conclusion holds in a measurable mixture of the above laws over finite moduli by conditioning first on the modulus. This observation supplies neither a modulus distribution nor uniform control of moments at a degenerating end.

\section{Polygonal Cuts}\label{poly}
\subsection{Two Diagonals on the Same Field}
In a disk with four cyclically ordered distinct boundary marks, take both hyperbolic diagonals. These cut transversely at one point. Use a Neumann GFF with a fixed additive pin, smooth background and optionally terms $-a_j\log|z-z_j|$ at the marks, with each $a_j<Q$. Let $\mathcal P,\mathcal Q$ denote the two decompositions and $\mathcal R$ their common refinement. Let $E_{\mathcal P}=H(p_{\mathcal P})+\sum p_U\sg_U$ with each component's own conformal radius.
\begin{proposition}\label{flip}
For this fixed decorated surface model all three expressions are finite and
\[
 E_{\mathcal P}-E_{\mathcal Q}
 =\dg\int\log\frac{r_{\mathcal Q(z)}(z)}{r_{\mathcal P(z)}(z)}\dd P(z)
 =\dg P(\tau_{\mathcal Q,\mathcal R}-\tau_{\mathcal P,\mathcal R}) .
\]
Here $\mathcal P(z)$ denotes the component at $z$ and $\tau_{\mathcal P,\mathcal R}$ is the additional loss from that component to the common refinement.
\end{proposition}
\begin{proof}
Koebe bounds the component radii by constant multiples of the distance to the boundary. Compact seam collars have area $O(\delta)$, including the crossing. Near a marked endpoint use a half-plane chart taking its diagonal to a vertical line and the mark to zero. Apply the boundary localization in Proposition~\ref{free}. On a half-annulus $R/2<|z|<R$ after dilation by $R$, the extra factors are $R^{-ta_j}$ and the bounded analytic test $|z/R|^{-ta_j}$ times a bounded smooth-background factor. The parent radius contributes $R^{F(t)}$ times the scaled parent radius power. On the resulting unit half-annulus the estimates of Proposition~\ref{free} are uniform. In fact the vertical seam stays away from the old boundary in this annulus, so only the ordinary free-arc sum and the interior collar estimate are needed. The same bounds apply to annuli cut into subregions by deterministic indicators.

For a moment exponent $0<e<p$ the total exponent in $R$ at the real center is
$e\gamma(Q-a_j)-e^2\gamma^2>0$
if $e$ is sufficiently small. This uses variance $2\log(1/R)$ for the outer Gaussian and Jensen for the unit annulus with its uniform $p$ moment. Shrink the parameter disk and sum over dyadic $R$. Away from the marks the proof of Proposition~\ref{free} applies directly. This establishes \eqref{cut} for all three decompositions. Subtract and telescope. In particular the second expression has the indicated order of the two incremental losses.
\end{proof}

If one retains the same parent reference in all the pieces then the expansion by labels just returns the same $\sg_D$ for both decompositions. At the level of laws on a common decoration, let $P_0\ll Q_0$ be probability measures of finite relative entropy. For either finite observation $J$, writing $p,q$ for its laws, the disintegration identity is
\[
 \KL(P_0\Vert Q_0)=\KL(p\Vert q)+
       \sum_{j:p_j>0}p_j\KL(P_0(\cdot\mid j)\Vert Q_0(\cdot\mid j)).
\]
Indeed on a positive atom the density is the product of $p_j/q_j$ and the conditional density. Integrate its logarithm. Subtracting the two identities compares the two observed costs by the opposite difference of hidden costs. This argument needs common laws. It gives no automatic identification of the laws obtained by welding two different pairs of quantum triangles.

\begin{corollary}[A Diagonal Comparison with Four Prescribed Areas]\label{quadlaw}
Use a boundary-mean pin. Given the old boundary length measure and the four areas of the common refinement, the two individual cut costs have a joint law equivalent to Lebesgue measure on $(0,\infty)^2$ almost surely. The difference $E_{\mathcal P}-E_{\mathcal Q}$ has law equivalent to Lebesgue measure on $\R$ under the same conditioning.
\end{corollary}
\begin{proof}
On the complement of the two diagonals use the four sector indicators and the two individual logarithmic losses. On an old boundary arc inside the closure of any given sector both losses tend to zero along a normal, by the interior tangent disk comparison. Each sector contains such an approach. The last two directions follow by approaching a regular point of each diagonal away from the crossing. Thus the closed cone is the whole nonnegative orthant in dimension six. All smooth compactly supported shifts away from the diagonals preserve the chosen pin, the charges and the old boundary measure. Apply Theorem~\ref{cone}, divide by the known total and take the difference. Under a difference map the preimage of a null set is null by Fubini, and the preimage of a set of positive measure has positive measure, by slicing the positive quadrant along lines of slope one.
\end{proof}

The length measure at the original boundary is finite here. Indeed a boundary insertion of strength $a_j<Q$ gives, for a sufficiently small power $u>0$, a dyadic length estimate with exponent $u\gamma(Q-a_j)/2-u^2\gamma^2/4>0$, by semicircle rescaling. Absolute continuity of the localized fields suffices for the almost sure assertion. The result applies under equivalent biases, for example strictly positive finite reweightings of the field with finite nonzero mean.

\section{Closed Surfaces and the Spherical Correction}\label{closed}
Let $D$ be a fixed closed Riemann surface. For a smooth conformal metric $g=\lambda^2|dz|^2$ put $B_g(q)=\int_D \lambda^{-F(\gamma q)}\dd M_{\gamma q}^h$, $H_g=\sg[B_g]$. Here the chart field includes the $Q\log\lambda$ term when the field is specified as a scalar in metric $g$. Changing the auxiliary metric for a given quantum surface keeps the chart field fixed. Use a mean-pinned GFF with smooth background, allowing finitely many distinct singularities $-a_j\log|z-z_j|$, $a_j<Q$.
\begin{proposition}\label{compact}
On a torus use the unique area-one flat metric. In genus at least two use the curvature $-1$ metric. Then $H_g$ exists and is invariant under conformal reparametrization, including change of marking. On the sphere, for any unit round metric $g$, let $\Delta_g$ denote half the chordal distance in a unit round realization. The finite expression
\[
 H_g-\dg I_g(P),\qquad
 I_g(P)=\iint\log\Delta_g(z,w)\dd P(z)\dd P(w)
\]
is independent of the round realization and the choice of unit round metric.
\end{proposition}
\begin{proof}
The metric power respects overlaps by the coordinate rule. At regular points apply Lemma~\ref{thinlayer} on a finite collection of compact patches. To work near a mark, repin by a smooth average outside a larger coordinate disk. This modifies the mass by $e^{tc}$ for a finite random $c$ at charge $t$. Inside that disk the field without its deterministic terms is a Dirichlet GFF plus an independent harmonic function, by orthogonal projection. After rescaling to the unit disk, the exact-log model has the same decomposition since its additional covariance $-\log|1-z\bar w|$ is positive semidefinite by its power series. On a smaller disk, condition on the harmonic function and cut it off away from the outer circle. Cameron--Martin equivalence transfers almost sure assertions from the exact-log model. We use moment bounds only before this transfer.

On $R/4<|z|<R/2$, $R=2^{-n}$, the substitution $z=Rw$ in the model gives the scalar
\[
 R^{2+t^2/2-ta_j}e^{tN_R},\qquad N_R\sim N(0,\log(1/R)),
\]
times independent unit-scale chaos tested against a uniformly bounded analytic factor. Indeed $|w|^{-ta_j}$ is bounded on this fixed ring, as are the metric and regular background factors. The countably many ring edges have zero mass by the compact first moment estimate. Lemma~\ref{thinlayer} bounds the expected supremum of the unit-scale integral. For $0<e<\min(1,2(Q-a_j)/\gamma)$, the exponent of $R$ in the $e$th moment at the center is
\[
 \xi_j=e\gamma(Q-a_j)-e^2\gamma^2/2>0 .
\]
Bounding the Gaussian exponential at the two real endpoints as in Proposition~\ref{free} retains an exponent at least $\xi_j/2$ for the supremum on a sufficiently small complex disk. Summability gives almost sure locally uniform convergence, simultaneously for the finite list of marks. This proves existence. Uniqueness of the two uniformizing metrics gives the asserted invariance in positive genus. In higher genus the covering-radius convention in \eqref{def} subtracts $\dg\log 2$ from $H_g$.

For the spherical energy first remove all singularities. For $1<p<4/\kappa$ the bulk $p$th moment of a ball of radius $r$ is at most $C r^{\xi(p)}$, $\xi(p)=(2+\kappa/2)p-\kappa p^2/2$ \cite{RV}. Choose $p>1$ close enough to one that $\xi(p)>2$ and $0<\eta<(\xi(p)-2)/p$. On dyadic grids the probabilities that some ball of radius $3r$ has mass above $r^\eta$ are summable, by the bound $Cr^{\xi(p)-2-p\eta}$. Grid comparison gives a uniform almost sure power bound. With the marks restored, Markov's inequality on the rings and Borel--Cantelli give a positive power bound at each marked center (take any power below $\xi_j/(2e)$ and sum inwards). In an arbitrary ball remove the $r^\theta$ neighborhoods of all marks. The removed mass has a positive power bound. The rest is at most a random constant times $r^{\eta-\theta\gamma\sum_j(a_j)_+}$. Take $\theta>0$ small. Thus $P$ is diffuse and the masses of $\{\Delta_g(z,w)<2^{-n}\}$ under $P^{\otimes2}$ are summable. This proves $I_g(P)>-\infty$.

Fix the chart field and put $g'=e^{2\sigma}g$. The multiplier is $e^{-F(\gamma q)\sigma}$, equal to one at $q=1$, so $P$ is unchanged. Along a real grid tending to one, the unnormalized positive measures for $g$ converge weakly to $AP$ by the analytic construction for a countable dense family of tests and the total mass. Since the multiplier difference quotient converges uniformly to $-\dg\sigma$,
\[
 B'_{g'}(1)-B'_g(1)=-\dg A P(\sigma),\qquad H_{g'}-H_g=\dg P(\sigma).
\]
The grid argument defines a common version for every round metric. Indeed the difference quotients above have their indicated limit on the same weak convergence event for every continuous $\sigma$. For each prescribed metric this limit agrees almost surely with the analytic derivative. For unit round metrics the chordal rule is
\[
 \log\Delta_{g'}(z,w)-\log\Delta_g(z,w)
 =(\sigma(z)+\sigma(w))/2 .
\]
Indeed in a stereographic chart $\Delta_g=|z-w|/\sqrt{(1+|z|^2)(1+|w|^2)}$, and the multiplier on the Euclidean difference under a M\"obius map is the geometric mean of the two absolute derivatives. Integration cancels the metric term.
\end{proof}

\par\medskip\noindent\textbf{Comparison with Mabuchi energy.}
Lacoin, Rhodes and Vargas \cite[(3.9)]{LRV} already combine derivative chaos with Green energy. We compare formulas in their smooth-background setting without insertions. With the same power normalization, the derivative term including the additive mode is $B'_g(1)/A$. Formally set the genus equal to zero and use $2\pi G_g=-\log\Delta_g-1/2$ on the unit sphere. The constant follows because $\Delta_g^2$ is uniform on $[0,1]$ under normalized round area with the first point fixed. The curvature term vanishes and the substituted expression is
$S_M^{\rm form}=4(I_g+1/2)+4B'_g(1)/(\dg A)$.
Thus the corrected observable equals $\log A+\dg/2-(\dg/4)S_M^{\rm form}$. This algebraic comparison assigns no new path integral to the sphere.

For any finite smooth transverse cut system away from the marks, on a closed surface one may retain the parent metric on every piece. Compact indicators suffice and refinement is exact. If a piece uses its own metric, the signed change is $\dg P(\log(\lambda_{\rm new}/\lambda_{\rm old}))$ with densities chosen piecewise, provided the log ratio can be differentiated as above. For pieces with inverse density comparable to distance to the seam this follows by the compact collar estimate of Lemma~\ref{thinlayer}. No constant here is uniform along a degenerating sequence of conformal structures.

\subsection{A Nonseparating Cut on a Flat Torus}
The range theorem also applies when a pin constrains the interior shifts. On a closed surface without boundary, add an independent centered normal of variance one to the mean-pinned GFF. Then the field is quasi-invariant under every smooth shift by splitting off its mean. The normalized area $P$ is unchanged by this auxiliary random constant. Consequently any integrable continuous vector of tests on the complement of fixed null seams has normalized average law equivalent to volume on the relative interior of its closed convex hull, by Corollary~\ref{hull}. This is a statement about the normalized averages alone. One cannot discard the auxiliary constant when conditioning also on unnormalized area.

Take the rectangular torus of sides $T$ and $1/T$ with Euclidean metric of area one. A vertical cut at horizontal coordinate zero produces the cylinder of width $T$. Its own covering radius is $(2T/\pi)\sin(\pi x/T)$ in horizontal distance $0<x<T$. With the reference conventions of \eqref{def}, the signed change from $H_g$ to the intrinsic cylinder entropy is
\begin{equation}\label{torcost}
 \dg\left(\log\frac{\pi}{2T}+P\big[-\log\sin(\pi x/T)\big]\right).
\end{equation}
Indeed the changed integrand inserts the cylinder radius to the power $F(\gamma q)$. Compact collars justify differentiation. The range argument gives equivalence to Lebesgue measure on
$(\dg\log(\pi/(2T)),\infty)$.
Consequently a negative change has positive probability precisely for $T>\pi/2$. This threshold compares the area-one flat reference with our covering-radius convention. Schwarz--Pick orders conformal radii of hyperbolic domains and gives no sign for this change from a flat reference.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\figfont]
\fill[mist] (0,0) rectangle (4.25,2.15);
\draw[slate,thick] (0,0) rectangle (4.25,2.15);
\foreach \x in {0,4.25}{\draw[umber,very thick,->] (\x,0)--(\x,1.35);}
\foreach \y in {0,2.15}{\draw[tealref,very thick,->] (0,\y)--(2.5,\y);}
\node at (2.125,1.075) {area $1$};
\node[below] at (2.125,0) {$T$};
\node[left] at (0,1.075) {$1/T$};
\begin{scope}[shift={(5.8,.62)},x=1.48cm,y=1cm]
\draw[->,slate] (0,0)--(3.9,0) node[right] {$T$};
\draw[->,slate] (0,-.98)--(0,1.95);
\draw[very thick,tealref,domain=.31:3.7,samples=95] plot (\x,{ln(pi/(2*\x))});
\fill[umber] (1.5708,0) circle (1.7pt);
\node[below left] at (1.5708,0) {$\pi/2$};
\node at (2.67,1.22) {$\log(\pi/(2T))$};
\end{scope}
\end{tikzpicture}
\caption{Identify equally colored pairs of sides. Opening the two vertical sides gives a cylinder. The graph shows the lower endpoint of the signed change divided by $\dg$. It crosses zero precisely when $T=\pi/2$.}\label{fig:torus}
\end{figure}

\section{Sampling a Bead by Area}\label{beadsec}
We can stop a Poisson process of beads at a prescribed duration, or disintegrate the thin disk measure at a prescribed total boundary length. Both leave infinitely many beads. In a coupling, the second law gives a strictly smaller area fraction for the bead seen from an area sample.

\subsection{The Two Sampling Rules}
Let $2<\kappa=\gamma^2<4$, $W=\kappa-2$, and put
\[
 \alpha=4/\kappa-1\in(0,1),\qquad \delta=\alpha/2 .
\]
Thus $0<W<\kappa/2$. By \cite[Definition 2.15]{AHS} the thin disk measure integrates, up to a fixed factor, Lebesgue measure in duration $t>0$ against a Poisson process on $[0,t]$ with bead intensity $\mathcal M^{\rm disk}_2(\kappa-W)$. The complementary weight is two. The two marks are boundary length samples. Forgetting them at perimeter $\ell$ gives an ordinary disk rescaled from perimeter one. Its perimeter intensity per unit time is
$c\ell^{-1-\alpha}\dd\ell$.
For this perimeter law see \cite[Lemma 2.16]{AHS}. See also \cite[\S2, Proposition 2.16]{ACSW} for the unmarked disk and its area law. Write $X$ for unit-perimeter area. It has inverse gamma law of shape $4/\kappa$, so $\EE X^\delta<\infty$. Bead areas are $w_i=\ell_i^2 X_i$ with independent unit disk marks.

At duration one put $L=\sum\ell_i$, $S=\sum w_i$, $p_i=w_i/S$. Given the beads let $P_*$ equal $p_i$ with probability $p_i$. Thus $\EE[-\log P_*\mid\text{beads}]=H(p)$. Fixed perimeter below refers to disintegration of the integrated disk measure by $L$, with the scaling version constructed in the proof.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\figfont]
\node[fill=mist,rounded corners,text width=3cm,align=center,minimum height=1.22cm] (a) at (0,0) {Time one\\$(\ell_i,X_i)$};
\node[fill=sand,rounded corners,text width=3cm,align=center,minimum height=1.22cm] (b) at (4.6,0) {Bias by\\$L^{-\alpha}/\EE L^{-\alpha}$};
\node[fill=mint,rounded corners,text width=3cm,align=center,minimum height=1.22cm] (c) at (9.2,0) {Set total length\\to $\ell$};
\draw[->,thick] (a)--(b);\draw[->,thick] (b)--(c);
\node[anchor=north,align=center] at (0,-.78) {$w_i=\ell_i^2 X_i$};
\node[anchor=north,align=center] at (4.6,-.78) {changes the law};
\node[anchor=north,align=center] at (9.2,-.78) {$w_i\mapsto(\ell/L)^2w_i$};
\end{tikzpicture}
\caption{Disintegration at fixed perimeter. The last operation preserves every share. The change of probability in the middle is responsible for the entropy increase.}\label{fig:bias}
\end{figure}

\begin{theorem}[A Product Law for the Sampled Area Fraction]\label{beads}
At any fixed positive duration $P_*$ has the law of $B\sim{\rm Beta}(1-\delta,\delta)$. At any fixed positive perimeter $P_*$ has the law of
\[
 BD,\qquad 0<D<1\ \text{almost surely},\qquad B\ \text{independent of } D ,
\]
where \eqref{mixD} gives the law of $D$. In particular, writing $\psi=(\log\Gamma)'$,
\begin{align*}
 \EE_{\rm duration}H(p)&=\psi(1)-\psi(1-\delta),\\
 \EE_{\rm perimeter}H(p)&=\psi(1)-\psi(1-\delta)+\EE[-\log D]
 \quad\in\big(\EE_{\rm duration}H(p),\infty\big).
\end{align*}
In both laws $\sum p_i^q$ has finite mean for every $q>\delta$.
\end{theorem}

The first law is the classical size-biased pick from normalized stable jumps \cite{Pitman}, and its entropy formula is standard \cite{Archer}. We derive both laws to locate the effect of the conditioning.

\begin{proof}
\textbf{The perimeter bias.}
At duration $t$ the perimeters have the law of those at time one multiplied by $t^{1/\alpha}$, with times stretched by $t$ and the same unit disk marks. Area fractions are unchanged. Both totals are positive and finite almost surely. For $L$ integrate $1\wedge\ell$ against the intensity. For $S$ use the jump law below. The time-one Poisson Laplace functional gives $\EE e^{-sL}=e^{-\lambda s^\alpha}$ for a constant $\lambda>0$, hence $\EE L^{-\alpha}=1/(\alpha\lambda\Gamma(\alpha))$ by the gamma integral. Substitute $\ell=t^{1/\alpha}L$ to get
$\dd t=\alpha\ell^{\alpha-1}L^{-\alpha}\dd\ell$.
Applying this change inside the nonnegative integral of a test of length and configuration shows that the perimeter-$\ell$ law uses the time-one sample biased by $L^{-\alpha}/\EE L^{-\alpha}$, followed by multiplication of lengths by $\ell/L$ and areas by $(\ell/L)^2$. The duration becomes $(\ell/L)^\alpha$. This defines a scaling version for every $\ell>0$ and transfers scale-invariant almost sure properties.

\par\medskip\noindent\textbf{The joint jump law.}
Changing variables to $w=\ell^2 X$ and $r=\ell/\sqrt w=X^{-1/2}$ gives the time-one intensity
\[
 Cw^{-1-\delta}\dd w\,\nu(\dd r),\quad
 C=(c/2)\EE X^\delta,\qquad
 \nu(g)=\EE[X^\delta g(X^{-1/2})]/\EE X^\delta .
\]
This proves finiteness of $S$ by integrability of $1\wedge w$. For $v\ge0$, $q>\delta$ set
\begin{align*}
 \Phi(v)&=C\int_0^\infty x^{-1-\delta}
         \int (1-e^{-x-vr\sqrt x})\,\nu(\dd r)\dd x,\\
 G_q(v)&=C\int_0^\infty x^{q-1-\delta}
         \int e^{-x-vr\sqrt x}\,\nu(\dd r)\dd x .
\end{align*}
Now $\Phi(0)=C\Gamma(1-\delta)/\delta$ by integration by parts. Splitting the exponent gives
$\max(\Phi(0),\lambda v^\alpha)\le\Phi(v)\le\Phi(0)+\lambda v^\alpha$
and $G_q(v)\le C\Gamma(q-\delta)$. Substituting $x=tw$ in the Poisson functional and distinguishing one jump by the Mecke formula gives, for $t>0$ now a Laplace variable,
\[
 \EE\left[e^{-tS-v\sqrt t L}\sum_i w_i^q\right]
 =e^{-t^\delta\Phi(v)}t^{\delta-q}G_q(v).
\]
At $v=0$ integration against $t^{q-1}\dd t/\Gamma(q)$ yields
\begin{equation}\label{pd}
 \EE\sum_i p_i^q=
 \frac{\Gamma(q-\delta)}{\Gamma(q)\Gamma(1-\delta)}
 =\EE B^{q-1}.
\end{equation}
The law of the pick follows by uniqueness of moments on $[0,1]$.

\par\medskip\noindent\textbf{The second negative moment.}
Use the gamma integrals for $S^{-q}$ and $L^{-\alpha}$, substituting $s=v\sqrt t$ in the length transform. Tonelli applies. The $t$ integral is
$\int_0^\infty t^{2\delta-1}e^{-t^\delta\Phi(v)}\dd t=1/(\delta\Phi(v)^2)$.
Division by $\EE L^{-\alpha}$ gives
\begin{equation}\label{tag}
 \EE_{\rm perimeter}\sum_i p_i^q
 =\frac{2\lambda}{\Gamma(q)}
   \int_0^\infty\frac{v^{\alpha-1}G_q(v)}{\Phi(v)^2}\dd v .
\end{equation}
The integrand at zero and infinity is dominated by constants times $v^{\alpha-1}$ and $v^{-1-\alpha}$ respectively.

Let $Z$ be independent of $r\sim\nu$, with density
$(2\sqrt\pi)^{-1}z^{-3/2}e^{-1/(4z)}$ for $z>0$. Its Laplace transform is $e^{-\sqrt s}$. Indeed the substitution $z=1/(4u^2)$ gives
$(2/\sqrt\pi)\int_0^\infty e^{-u^2-s/(4u^2)}\dd u$. As a function of $a=\sqrt s/2>0$ its derivative equals $-2$ times itself by $u\mapsto a/u$, and it tends to one at zero. Set $d=(1+v^2r^2 Z)^{-1}$. Mixing $e^{-vr\sqrt x}$ and integrating in $x$ gives $G_q(v)=C\Gamma(q-\delta)\EE d^{q-\delta}$. Define $D$ by
\begin{equation}\label{mixD}
 \EE f(D)=2\lambda C\Gamma(1-\delta)
 \int_0^\infty \frac{v^{\alpha-1}}{\Phi(v)^2}
        \EE[d^{1-\delta} f(d)]\dd v .
\end{equation}
This is a probability by \eqref{tag} at $q=1$ and gives full mass to $(0,1)$. Equations \eqref{pd} and \eqref{tag} now give the moments of the independent product $BD$. Compact moment determinacy proves the law. A choice $\delta<q<1$ bounds the logarithmic moments since $-\log x\le x^{q-1}/(1-q)$ on $(0,1]$. Differentiate the beta integral at one to compute $\EE[-\log B]$. Strictness follows from $D<1$ almost surely.
\end{proof}

\begin{remark}
Only positivity and $\EE X^\delta<\infty$ were used for the mark law. No independence between total area and normalized jumps was assumed. The comparison is a coupling for one pick and gives no coordinatewise ordering of the ranked partitions.
\end{remark}

\paragraph{How Large Is the Effect?}
At $\kappa=8/3$ two independent area samples hit the same bead about $75\%$ of the time under fixed duration. The probability falls to about $64\%$ under fixed perimeter. Table~\ref{tab:values} gives some further values. To reproduce the perimeter column let $T(q)$ denote \eqref{tag}. The two entries are $-T'(1)$ and $T(2)$. Differentiation follows from the power bound for $q$ just below one.

Choose units so that $C=1$ and $r^2$ under $\nu$ has rate $1/4$. In the notation of \eqref{mixD}, $Y=r^2Z$ is the ratio of independent unit-rate gamma variables of shapes $1+\delta$ and $1/2$, since $(4Z)^{-1}$ has the latter law. Then
\[
 \Phi(v)=\Phi(0)\EE(1+v^2Y)^\delta,\qquad
 G_q(v)=\Gamma(q-\delta)\EE(1+v^2Y)^{\delta-q},
 \qquad\lambda=\Phi(0)\EE Y^\delta .
\]
These identities follow by the same exponential mixture as in \eqref{mixD}, and by taking $v\to\infty$ for the last equality. The expectations are beta integrals after the substitution $y\mapsto y/(1+y)$.

\begin{table}[!ht]
\centering
\begin{tabular}{@{}ccccc@{}}
\toprule
 & \multicolumn{2}{c}{Mean Shannon entropy (nats)} & \multicolumn{2}{c}{Same-bead probability}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$\kappa$ & Duration & Perimeter & Duration & Perimeter\\
\midrule
$12/5$ & 0.7410 & 1.0044 & 0.6667 & 0.5665\\
$8/3$  & 0.5086 & 0.7557 & 0.7500 & 0.6438\\
$3$    & 0.3135 & 0.5101 & 0.8333 & 0.7382\\
$7/2$  & 0.1241 & 0.2256 & 0.9286 & 0.8725\\
\bottomrule
\end{tabular}
\caption{Numerical illustrations. The duration values come from \eqref{pd}. For the perimeter law we integrate in $\log v$ and use a centered difference at one. The strict comparisons are proved independently of these approximations.}\label{tab:values}
\end{table}
\subsection{Ordering the Entire Area Partition}\label{sec:order}
A law for one sampled mass determines expected power sums. It does not specify the dependence between the largest beads. We next construct all ranks on one probability space. For $b\ge0$ let $\mathsf P_b$ denote the law of the decreasing rearrangement of $(w_i/S)$ at time one under the density
\[
 \frac{L^{-b}}{\EE L^{-b}} .
\]
Thus $\mathsf P_0$ is the duration law and $\mathsf P_\alpha$ the perimeter law. It helps to distinguish the two mass partitions here. Before the area marks are applied, the normalized \emph{lengths} under this bias have the classical $\mathrm{PD}(\alpha,b)$ law by \cite[Definition 11]{Pitman}, since a deterministic change of scale of the stable total cancels from the normalized density. For related generalized gamma mixtures see \cite{James}. At $b=0$ the normalized \emph{areas} have law $\mathrm{PD}(\delta,0)$ by the joint jump law. For $b>0$ the bias uses the length $L$ even though we normalize by the area $S$. A coupling ordering lengths would have to survive squaring, independent area marks, reordering and normalization. The next two lemmas instead work with the area intensity itself. We write $p^{(b)}$ for a partition with law $\mathsf P_b$.

\begin{lemma}[Mixing over Perimeter Tilts]\label{tilt}
Write $h(y)=\int e^{-yr}\nu(\dd r)$ with the mark law of the preceding proof. For $b>0$ draw $s$ so that $\lambda s^\alpha$ has gamma law of shape $b/\alpha$ and rate one. Conditional on $s$, take a Poisson process of areas with intensity
\begin{equation}\label{rho}
 \rho_s(x)\dd x=Cx^{-1-\delta} h(s\sqrt x)\dd x .
\end{equation}
Rank and normalize these points. The law is $\mathsf P_b$. At $b=0$ set $s=0$ deterministically.
\end{lemma}
\begin{proof}
For a nonnegative test of the partition insert
$L^{-b}=\Gamma(b)^{-1}\int_0^\infty s^{b-1}e^{-sL}\dd s$.
The mixing density is proportional to $s^{b-1}e^{-\lambda s^\alpha}$, which is integrable. Under the normalized exponential tilt, dividing the Poisson Laplace functional with the extra test by its value without the test multiplies the joint intensity at $(x,r)$ by $e^{-sr\sqrt x}$. Integration in $r$ gives \eqref{rho}. In particular the mark law in $h$ already includes the $X^\delta$ bias. Tilting the total area instead would give a different intensity.
\end{proof}

\begin{lemma}[Comparison of Inverse Tails]\label{inverse}
Let $U_s(x)=\int_x^\infty\rho_s(y)\dd y$ and let $J_s$ be its decreasing inverse on $(0,\infty)$. If $s>0$ then $J_s(u)/J_0(u)$ is strictly increasing in $u$ for any positive mark law. For the disk marks the ratio $J_{s_2}(u)/J_{s_1}(u)$ is strictly increasing whenever $0\le s_1<s_2$.
\end{lemma}
\begin{proof}
Each tail is continuously differentiable, strictly decreasing from infinity to zero since $h(0)=1$ and $0<h\le1$. Logarithmic differentiation gives
\begin{align}
 -\frac{\dmu\log J_s(u)}{\dmu\log u}
 &=\frac{U_s(x)}{x\rho_s(x)}
   =m(s\sqrt{x}),\qquad x=J_s(u), \label{elastic}\\
 m(y)&=\int_1^\infty t^{-1-\delta}\frac{h(y\sqrt t)}{h(y)}\dd t .\notag
\end{align}
For every $y>0$ we have $m(y)<m(0)=1/\delta$, proving the first assertion.

For disk marks $X$ has inverse gamma shape $1+2\delta$ and some scale $c_*>0$. Consequently $r^2$ under $\nu$ has gamma shape $1+\delta$ and rate $c_*$. Under the extra density $e^{-yr}/h(y)$, the variable $v=yr$ for $y>0$ has density proportional to
\[
 v^{1+2\delta}\exp\{-v-c_* v^2/y^2\},\qquad v>0 .
\]
As $y$ increases the ratio of the new to the old density is strictly increasing in $v$. Thus the expectation of the strictly decreasing function $e^{-(\sqrt t-1)v}$ strictly decreases for each $t>1$. Indeed its covariance with the likelihood ratio under the old density is negative, by taking two independent copies and multiplying the two differences. This expectation is exactly $h(y\sqrt t)/h(y)$. Hence $m$ strictly decreases.

The argument of $m$ must also be compared at the two inverse points. For $s>0$,
\[
 U_s(x)=s^{2\delta} U_1(s^2x),\qquad
 s^2 J_s(u)=J_1(u/s^{2\delta}).
\]
The last quantity increases strictly with $s$. Subtracting \eqref{elastic} at the two parameters proves the claim.
\end{proof}

\begin{proposition}[Strict Majorization]\label{major}
There is one coupling of all the disk laws $\mathsf P_b$, $b\ge0$, such that almost surely for every $0\le b_1<b_2$,
\begin{equation}\label{rank}
 \frac{p_i^{(b_2)}}{p_i^{(b_1)}}\ \text{increases strictly in }i,\qquad
 \sum_{i=1}^n p_i^{(b_2)}<\sum_{i=1}^n p_i^{(b_1)}
 \quad(n\ge1).
\end{equation}
The comparison with $b_1=0$ holds for arbitrary positive marks with $\EE X^\delta<\infty$.
\end{proposition}
\begin{proof}
Use a rate-one Poisson process with arrival times $0<\Gamma_1<\Gamma_2<\cdots$ independent of a unit-rate gamma subordinator $(Y_t)_{t\ge0}$ with $Y_t\sim{\rm Gamma}(t,1)$ for $t>0$ and $Y_0=0$. Equivalently use a Poisson process of positive jumps with intensity $\dd t\, e^{-x}\dd x/x$. Its Laplace exponent is $\log(1+u)$ by differentiation in $u$. Almost surely every rational time interval has a strictly positive increment, hence the path is strictly increasing. Take
\[
 s_b=(Y_{b/\alpha}/\lambda)^{1/\alpha},\qquad
 p_i^{(b)}=\frac{J_{s_b}(\Gamma_i)}{\sum_j J_{s_b}(\Gamma_j)} .
\]
The inverse tail construction follows by counting points above each level and using independence on disjoint intervals. Thus Lemma~\ref{tilt} gives the marginals. The resulting array is measurable, since $\{J_s(u)>x\}=\{U_s(x)>u\}$ and the subordinator has measurable paths. At any finite $s$ the intensity is positive and diffuse. On the single event of strict ordering of the arrivals, all the resulting sequences are strictly decreasing. All denominators are strictly positive and bounded above by $\sum_i J_0(\Gamma_i)<\infty$ on a single event, since $U_s\le U_0$. Lemma~\ref{inverse} proves the strict ratio assertion, as normalization multiplies each ratio by the same scalar.

Write $p=p^{(b_1)},\,q=p^{(b_2)}$. For any $n$, absolute convergence and the common total give
\begin{equation}\label{cross}
 \sum_{i\le n}(p_i-q_i)=\sum_{i\le n<j}(p_iq_j-q_ip_j)>0 .
\end{equation}
Every summand is strictly positive. The sum of their absolute values is bounded by two by comparison with the two product measures. For the identity, expand the right side as $P_n(1-Q_n)-Q_n(1-P_n)$ for the two leading masses $P_n$ and $Q_n$. The proof uses only simultaneous deterministic comparisons after fixing the two Poisson processes. It also proves the stated general-mark comparison with the untilted law.
\end{proof}

\begin{corollary}[Entropies and Repeated Sampling]\label{renyi}
In this coupling all the following inequalities hold simultaneously for $b_2>b_1\ge0$. Define
\[
 H_r(p)=\frac{\log\sum_i p_i^r}{1-r}\quad(0<r<\infty,\ r\ne1),
 \qquad H_1=H,\qquad H_\infty=-\log p_1 .
\]
For $\delta<r\le\infty$, $H_r(p^{(b)})$ is finite and strictly increasing in $b$, with finite strictly increasing mean. For $0<r\le\delta$ the entropy is infinite. For each integer $n\ge2$ the conditional expected number of beads hit by $n$ independent area samples increases strictly with $b$. In particular the probability that two samples fall in the same bead decreases strictly.
\end{corollary}
\begin{proof}
Since $U_s(x)\sim C x^{-\delta}/\delta$ at zero by dominated convergence after dilation, for every fixed path of arrivals with $\Gamma_i/i\to1$ we have $J_s(\Gamma_i)\sim(C/(\delta i))^{1/\delta}$ for every finite $s$. This proves the exact summability threshold. For each $b$, the mean power sum at any $r>\delta$ is finite by Cauchy--Schwarz against $L^{-b}$ and the finite second moment of $\sum p_i^r$ at duration one. For the latter, the diagonal is \eqref{pd} at $2r$. For distinct jumps the two-point Mecke formula gives
\[
 \frac{C^2\Gamma(r-\delta)^2}{\Gamma(2r)}
 \int_0^\infty t^{2\delta-1}e^{-t^\delta\Phi(0)}\dd t<\infty .
\]
All negative moments of $L$ are finite by Lemma~\ref{tilt}. For entropy of order $r$ choose $\delta<u<\min(1,r)$, with the obvious convention at infinity. The entropy is bounded by $H_u$ by convexity of the log power sum (or Jensen under a size-biased pick), and $\log x\le x$ for $x\ge1$ gives integrability.

For $0<t<1$ set $F_p(t)=\sum_i(p_i-t)_+$. This is the maximum over $k\ge0$ of $\sum_{i\le k}p_i-kt$. Thus $F_p\ge F_q$, strictly for $q_1<t<p_1$. For each of the concave functions
\[
 f(x)=-x\log x,\quad x^r\ (0<r<1),\quad -x^r\ (r>1),
 \quad 1-(1-x)^n\ (n\ge2)
\]
use the Dirichlet Green kernel on the unit interval to write
\[
 \sum_i f(p_i)= f(1)+
 \int_0^1\big[(1-t)-F_p(t)\big](-f''(t))\dd t .
\]
Indeed the individual kernel is $x(1-t)-(x-t)_+\ge0$. Integrating on either side of $x$ gives $f(x)-xf(1)$, since $tf'(t)\to0$ at zero. Tonelli justifies the sum. Strictness follows on the displayed interval, and the signs in the definition of $H_r$ give the assertion on either side of one. The maximum mass treats infinity. Finally the last sum is the conditional mean number of occupied beads by the indicator formula. It is bounded by $n$.
\end{proof}

\paragraph{A Second Proof by Secant Slopes.}
Here is a direct argument useful for the strict inequalities on infinite sequences. For $p,q$ as in \eqref{cross}, let $k$ be the first index with $q_k>p_k$. Such an index exists by equality of the total masses and $q_1<p_1$, so $k\ge2$. The ratio condition gives $p_i<q_i$ for $i\ge k$, and $q_i\le p_i$ before $k$. For any strictly concave $f$ on $[0,\infty)$ for which both sequences of values are absolutely summable, set
\[
 m=\frac{f(q_{k-1})-f(q_k)}{q_{k-1}-q_k}.
\]
Whenever $p_i<q_i$, the interval $[p_i,q_i]$ lies to the left of $[q_k,q_{k-1}]$, possibly sharing an endpoint. Its slope is strictly larger than $m$. When $q_i<p_i$, the interval $[q_i,p_i]$ lies to the right and has strictly smaller slope. This follows by applying the adjacent secant inequality once at a common endpoint, or twice across a gap. Thus
\[
 f(p_i)-mp_i\le f(q_i)-mq_i
\]
with strict inequality at $k$. Summing and cancelling the linear terms proves strict increase. Apply this to $-x\log x$, $x^r$ for $0<r<1$, or $-x^r$ for $r>1$ in the summable range. This proof uses strict decrease of $q$ as well as the ratio property. It never sums a possibly unbounded derivative.

For instance, knowing that the $n$ largest beads carry fraction $x$ at fixed duration, the paired perimeter sample has more than $1-x$ of its area outside its own $n$ largest beads. This statement concerns the coupling. It does not identify the surfaces before and after a deterministic rescaling.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.96cm,y=3.8cm,font=\figfont]
\foreach \x/\a/\b in {1/.55/.40,2/.25/.25,3/.13/.20,4/.07/.15}{
 \fill[tealref] (\x-.32,0) rectangle (\x-.03,\a);
 \fill[umber] (\x+.03,0) rectangle (\x+.32,\b);
 \node[below] at (\x,0) {$\x$};}
\draw[slate,->] (.4,0)--(4.95,0);
\node[tealref] at (2.95,.57) {$p_i$};
\node[umber] at (3.78,.57) {$q_i$};
\node at (2.62,-.185) {Rank};
\begin{scope}[shift={(6.1,0)},x=1.2cm,y=2.4cm]
\draw[slate,->] (0,0)--(4.55,0);\draw[slate,->] (0,0)--(0,1.17);
\draw[thick,tealref] (0,0)--(1,.55)--(2,.8)--(3,.93)--(4,1);
\draw[thick,dashed,umber] (0,0)--(1,.4)--(2,.65)--(3,.85)--(4,1);
\foreach \x/\a/\b in {1/.55/.40,2/.8/.65,3/.93/.85,4/1/1}{
 \fill[tealref] (\x,\a) circle (1.6pt);
 \draw[umber,thick] (\x,\b) circle (2.2pt);
 \node[below] at (\x,0) {$\x$};}
\node[left] at (0,1) {$1$};
\node at (2.25,-.29) {Leading ranks};
\end{scope}
\end{tikzpicture}
\caption{A finite illustration of \eqref{cross}, with shares $(55,25,13,7)/100$ and $(40,25,20,15)/100$. The ratios increase and every proper leading sum decreases. In the infinite partition there is no last rank, so the comparison is strict at every finite index.}\label{fig:ranks}
\end{figure}

\subsection{A Fractional Moment at Unit Perimeter}\label{sec:half}
We give the estimate needed to sum the analytic functions over the beads. A moment of order strictly larger than $\delta$ suffices, and $\delta<1/2$. This permits a direct proof using the length normalization near a marked point.

\begin{lemma}[One Half Moment]\label{half}
Let $2<\kappa<4$. On an ordinary unit-perimeter disk there is $d>0$ such that the analytic version of \eqref{def} satisfies
\[
 \EE\left[\sup_{|q-1|\le d}|B_D(q)|^{1/2}\right]<\infty .
\]
\end{lemma}
\begin{proof}
Use the disk with three distinct boundary marks of charge $\gamma$, then forget the marks \cite[Definitions 5.3 and 5.7]{HL}. In a boundary-mean-zero disk chart write $h$ for the free field with these deterministic singularities added and $L_0$ for its total boundary length before normalization. We take zero bulk cosmological constant. In \cite[(5.7)--(5.8)]{HL} the three charges obey $\gamma<Q$ and $Q-3\gamma/2=(2-\kappa)/\gamma<0$. The insertion kernel $\gamma G(z,w)/2$ at a boundary point is $-\gamma\log|z-w|$ in this pin. The unit law uses $h-(2/\gamma)\log L_0$ under density proportional to
$L_0^{2Q/\gamma-3}=L_0^{2\delta-1}$.
Indeed $2Q/\gamma-3=4/\kappa-2$, and the additive mode has density proportional to $\exp((3\gamma/2-Q)c)\dd c$ and boundary length is $e^{\gamma c/2}L_0$. The length is positive and finite. Near a mark it suffices to sum small positive powers of the length in a locally repinned chart, as verified below. The removed scalar multiplies the entire chart length by one finite random constant. On a regular arc the length has all negative moments by subcritical chaos \cite{RV}. In particular so does $L_0$, by restriction. Below we may use a fixed regular subarc mass $L_{\rm reg}\le L_0$ for any residual negative powers.

Here are details ensuring that the localization used for moments is valid. In a half-plane coordinate around a boundary point, the covariance of the Gaussian part is
$-\log|z-w|-\log|z-\bar w|+f(z)+f(w)$
on a sufficiently small half-disk, with $f$ smooth. Indeed the boundary-mean-zero disk kernel is $-\log|z-w|-\log|1-z\bar w|$ and the chart can be chosen fractional linear. Scale the patch to unit size and subtract the average of the Gaussian part on the unit semicircle. The one-variable terms cancel and averaging the two logarithms gives precisely the reflected kernel on the half-disk. The subtracted scalar has every exponential moment. It need not be independent of the repinned field. Smooth deterministic factors and changes of coordinates on the closed patch are bounded above and below. The same argument on a regular subarc reduces the negative moment assertion to the usual one-dimensional log kernel, using H\"older for the scalar. This direct repinning avoids transporting moments by mere equivalence of measures.

\par\medskip\noindent\textbf{A Common Normal Variable for Area and Length.}
On this chart let $C_0$ be the removed scalar and $X$ the repinned centered field on the unit half-disk. The marked field there is $X+C_0-\gamma\log|z|$ plus a smooth deterministic term. For $R=2^{-n}$, $n\ge1$, put $G_R$ equal to the semicircle average of $X$ at radius $R$. On $|w|<1$ write
\[
 X(Rw)=G_R+X^{(R)}(w),\qquad
 \Var G_R=2\log(1/R).
\]
Indeed the average of the reflected kernel against the semicircle is $2\log(1/R)$ at every point strictly inside it, by the circular mean of the logarithm. Subtraction gives the original reflected kernel for $X^{(R)}$ and zero covariance with $G_R$. This proves independence as Gaussian distributions and hence for measurable functions of $X^{(R)}$. No independence from $C_0$ is used.

Use rings $R/4<|z|<R/2$ and the boundary arc $R[5/16,7/16]$. These rings partition a punctured neighborhood up to countably many null arcs. The fixed rescaled ring stays away from the pin and the marked point. Write $B_{h,R}$ for its unnormalized contribution. Rescaling the circle cutoff gives the identities
\begin{align*}
 B_{h,R}(q)&=e^{\gamma q C_0}R^{\gamma q(Q-\gamma)}
     e^{\gamma q G_R} T_R(q),\\
 L_{\rm arc}&=e^{\gamma C_0/2}R^{\gamma(Q-\gamma)/2}
     e^{\gamma G_R/2} V_R .
\end{align*}
In the first line, $2+(\gamma q)^2/2+F(\gamma q)-\kappa q=\gamma q(Q-\gamma)$. In the second the exponent is $1+\kappa/4-\kappa/2$. The real identities extend to the analytic versions by the countable real-grid argument. The residual length $V_R$ dominates a fixed positive constant times the length of the rescaled arc for $X^{(R)}$. In particular $\sup_R\EE V_R^{-s}<\infty$ for every $s>0$. To verify finiteness at a mark, use both boundary intervals $R/4<|x|<R/2$ and remove the factor $e^{\gamma C_0/2}$ pathwise. The remaining length has $u$th moment for $0<u<1$ bounded by a constant times
\[
 R^{u\gamma(Q-\gamma)/2-\kappa u^2/4},
\]
by the same decomposition and Jensen's inequality on the fixed rescaled intervals, which have bounded first moments. The exponent is positive for $0<u<2\delta$. Subadditivity gives finite total length almost surely, and restoring $C_0$ preserves this conclusion.

Let $T_R^*=\sup_{|q-1|\le d}|T_R(q)|$. We have
\[
 \sup_R\EE (T_R^*)^p<\infty
 \quad\text{for some }1/2<p<\min(1,2/\kappa)
\]
for all sufficiently small $d$. Indeed the parent radius divided by $R$ is comparable to rescaled height, and the remaining background and $|w|^{-\kappa q}$ are bounded analytic factors on the fixed ring. Apply the reference box estimate in Proposition~\ref{free} with the ring indicator and use Lemma~\ref{thinlayer} away from the straight edge. The pair $(T_R^*,V_R)$ is independent of $G_R$. Its entries may be dependent.

\par\medskip\noindent\textbf{Using Part of the Perimeter at the Same Scale.}
Write $v=\Re q$ and choose
\[
 1<a<\min(2p,3/2),\qquad
 0<d<\min(\delta/4,1-2\delta)
\]
within the preceding analytic neighborhood. These inequalities are possible since $p>1/2$ and $0<\delta<1/2$. The normalizing power $L_0^{-2q}$ enters the half moment together with the density. As $v>\delta$, we have
\[
 L_0^{2\delta-1-v}
 =L_0^{-(1-\delta)}L_0^{-(v-\delta)}
 \le L_{\rm arc}^{-(1-\delta)} L_{\rm reg}^{-(v-\delta)} .
\]
In particular the same random scale appears in the numerator and the first denominator. Put $e_\pm=(\delta\pm d)/2$. Then
\begin{equation}\label{cancel}
\begin{aligned}
 &L_0^{2\delta-1}\sup_{|q-1|\le d}|L_0^{-2q} B_{h,R}(q)|^{1/2}\\
 &\qquad\le K (T_R^*)^{1/2} V_R^{-(1-\delta)}
           \sum_\pm R^{\gamma(Q-\gamma)e_\pm}e^{\gamma e_\pm G_R}.
\end{aligned}
\end{equation}
One may take $K=C e^{C|C_0|}\sum_\pm L_{\rm reg}^{-(1\pm d-\delta)}$, which has every finite positive moment. The sum bounds the maximum of an exponential of an affine function of $v$ since the net coefficient of $\gamma G_R$ is $(v-1+\delta)/2$.

Remove $K$ by H\"older with conjugate exponents $a/(a-1)$ and $a$. The remaining residual product has uniformly bounded $a$th moment by H\"older with exponents $2p/a$ and $2p/(2p-a)$. Take the Gaussian expectation independently of this residual product. Since $\gamma(Q-\gamma)=\kappa\delta$, each sign gives after taking the $a$th root a power of $R$ with exponent
\[
 \gamma(Q-\gamma)e_\pm-a\kappa e_\pm^2
 =\kappa e_\pm(\delta-a e_\pm)>0 .
\]
Indeed $3\delta/8<e_\pm<5\delta/8$ and $a e_\pm<15\delta/16$. Thus the expected half powers are summable.

On regular patches one uses the $p$th moment directly and removes all remaining negative powers by H\"older. Only finitely many patches are used, with a measurable partition on overlaps. Subadditivity of the square root, normal convergence of the analytic series and the countable real-grid identification prove the assertion.
\end{proof}

\begin{proposition}[Entropy of the Beaded Surface]\label{poissonbulk}
For the full range $2<\kappa<4$ the sum of the disk functions \eqref{def} has a locally analytic version around one at fixed duration and under every $\mathsf P_b$ with the corresponding marked law, including after rescaling to fixed perimeter. In particular
\[
 \sg_{\rm beads}=H(p)+\sum_i p_i\sg_i
\]
with an absolutely convergent series, independent of enumeration.
\end{proposition}
\begin{proof}
The $i$th bead contributes $\ell_i^{2q}B_i(q)$ with $B_i$ the unit disk function. For $d$ as in Lemma~\ref{half}, decreased so that $1-d>\alpha$, the expected sum of the square roots of the suprema for $\ell_i\le1$ at time one is bounded by
\[
 c\,\EE\big[\sup_{|q-1|\le d}|B_i(q)|^{1/2}\big]
 \int_0^1 \ell^{1-d-1-\alpha}\dd\ell <\infty
\]
by the Poisson expectation formula. This implies summability of the suprema themselves. There are finitely many larger beads, each with its own almost surely analytic function on the same parameter disk. No uniformity as $\kappa$ approaches an endpoint is needed. Cauchy's estimate gives absolute summability of derivatives on shrinking the disk. Corollary~\ref{renyi} gives $H(p)<\infty$, hence $\sum_i w_i|\log w_i|<\infty$. If $A_i(q)=\ell_i^{2q}B_i(q)$, then $A_i(1)=w_i$ and
$w_i\sg_i=w_i\log w_i-A_i'(1)$ by shift invariance. Both terms on the right are absolutely summable. Division by $S$ and expansion of $\log(w_i/S)$ give the identity. Transfer by absolute continuity and the common dilation, which multiplies the analytic sum by a factor of the form $c_1^{2q}$ and leaves its entropy unchanged.
\end{proof}

Taking $b_1=0$ and $b_2=\alpha$ in Proposition~\ref{major} and Corollary~\ref{renyi}, and applying Proposition~\ref{poissonbulk}, proves Theorem~\ref{mainbeads}.

\section{Windows on Cones and Wedges}\label{windows}
Take an $a$-quantum cone or thick $a$-quantum wedge, $a<Q$, with its two distinguished ends at zero and infinity \cite[Definitions 4.5 and 4.10, Propositions 4.7 and 4.13]{DMS}. Use the circle average embedding. Write $\bar h_r$ for the circle or semicircle average about zero and set
\[
 R_s=\max\{r>0:\bar h_r+Q\log r=s\},\qquad
 Z_s=\sg_{U_s},\quad U_s=B(0,R_s)\cap D ,
\]
where $D=\zz$ or $\HH$. Use the covering radius of the window itself. Under a change of representative fixing the ends, the average acquires exactly the compensating logarithm, so these are intrinsic windows with a fixed field level. In the variable $t=-\log r$, the radial level for $t\ge0$ is Brownian motion with variance rate one on the cone and two on the wedge, with drift $-(Q-a)$. For negative times the reversed path is conditioned to remain positive. This gives continuity and limits $-\infty,+\infty$ at the two ends for $\bar h_r+Q\log r$, with $R_0=1$. Last crossings are strictly ordered and exhaust the surface.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\figfont]
\filldraw[mint,draw=slate,thick] (0,0) circle (1.35);
\filldraw[fill=white,draw=tealref,thick] (0,0) circle (.56);
\fill (0,0) circle (1.3pt);
\foreach \x/\y/\f in {-.71/.56/f,.86/-.44/g}{\fill[umber] (\x,\y) circle (.16);\node[right] at (\x+.07,\y+.14) {$\f$};}
\node at (0,-1.7) {Two disjoint shifts};
\begin{scope}[shift={(3.2,0)}]
\draw[slate,->] (0,-1.36)--(0,1.48);
\draw[slate,->] (0,0)--(7.2,0) node[right] {$\log r$};
\draw[umber,dashed] (0,-.77)--(6.95,-.77);
\node[left] at (0,-.77) {$-1$};\node[left] at (0,0) {$0$};
\draw[slate,dotted] (2.1,-1.2)--(2.1,-.77) (5,-1.2)--(5,0);
\draw[very thick,tealref] (.14,-1.24)--(.55,-.98)--(.94,-1.08)--(1.34,-.59)--(1.54,-.91)--(1.86,-1.04)--(2.1,-.77)--(2.38,-.29)--(2.68,-.47)--(2.94,-.22)--(3.25,-.42)--(3.69,.27)--(4.08,-.11)--(4.54,-.35)--(5,0)--(5.36,.36)--(5.71,.19)--(6.18,.8)--(6.45,.68)--(6.88,1.22);
\fill[umber] (2.1,-.77) circle (2pt);\fill[umber] (5,0) circle (2pt);
\node[below] at (2.1,-1.2) {$\log R_{-1}$};\node[below] at (5,-1.2) {$\log R_0=0$};
\node at (2.6,1.07) {$\bar h_r+Q\log r$};
\end{scope}
\end{tikzpicture}
\caption{Last crossings in a cone, drawn schematically. Small perturbations supported strictly between the two radii leave the smaller window unchanged. They can change the larger entropy.}\label{fig:win}
\end{figure}

\begin{theorem}\label{windowthm}
For each fixed $s$, $Z_s$ is well-defined and finite almost surely. The process is stationary in finite-dimensional law. For any deterministic sequence $c_n$, $Z_n-c_n$ cannot converge in probability to a finite random variable as integers $n\to\infty$.
\end{theorem}
\begin{proof}
\textbf{Existence at the unit window.}
By the radial and angular decompositions in \cite[\S4]{DMS}, the restriction to the open unit disk or half-disk has the law of the ordinary circle-pinned whole-plane or semicircle-pinned free field plus $-a\log|z|$. Near zero use the marked ring estimates of Propositions~\ref{compact} and~\ref{flip}, respectively. In the cone the window radius factor is smooth and positive near zero. In the wedge it is comparable to height there.

For estimates up to the artificial circle, extend the \emph{ordinary} field in this representation and repin it at radius two. The difference is a random constant, harmless for analytic existence. The new covariance inside radius two is $\log(2/|z-w|)$ on the plane and the sum of that kernel and its reflection on the half-plane. In particular there is no irregular covariance remainder across the unit circle. This construction uses only the restriction law inside the window and makes no assertion about the conditioned exterior. Along the artificial arc, away from the real line, the compact collar estimate applies with distance power $F(t)$ at charge $t$. Along the physical boundary use the free-arc estimate. Near a corner a smooth chart straightens the two perpendicular arcs. In a box of height and width comparable to $s$ the part within distance $s2^{-j}$ of the artificial edge has relative area $O(2^{-j})$. Koebe comparison therefore gives precisely the layer sum of Proposition~\ref{free}, with exponent $F(t)$ also for the relative distance. This proves existence at level zero.

\par\medskip\noindent\textbf{Re-embedding at the last crossing.}
Write $T_s h=h(R_s\,\cdot)+Q\log R_s-s$. These are measurable operations since the last crossing can be read from the continuous path with the specified limits. By \cite[Propositions 4.7(i), 4.13(i)]{DMS}, $T_s h$ has the original law for deterministic $s$. Directly from the definition,
\[
 R_u(T_s h)=R_{s+u}(h)/R_s(h),\qquad T_u(T_s h)=T_{s+u}h .
\]
Thus the entropy of the unit window evaluated on $T_s h$ is finite for each fixed $s$, and these variables are stationary in finite-dimensional law. A common rotation of a cone leaves this functional unchanged.

We identify this version with $Z_s$. At every charge $t$ in a countable real grid around $\gamma$, use the simultaneous conformal map theorem \cite[Theorem 1.4]{SS} locally. On a countable cover by interior disks away from zero one may couple with the ordinary field using the same angular field. The radial difference and the marked term are continuous on each compact subdisk. The ordinary field is locally a Dirichlet GFF plus a continuous term after repinning, and continuous additions act by continuous multipliers. Hence the same event works for a dilation chosen from the field. In applying the map rule at charge $t$, replace its background charge $2/t+t/2$ by $Q$. This introduces the constant factor $R_s^{F(t)}$ in the pulled-back mass, canceled by $r_{U_s}(R_s z)^{F(t)}=R_s^{F(t)}r_{U_0}(z)^{F(t)}$ when the two weighted integrals are compared. Exhaust the interior and use the analytic version from the grid. The remaining multiplier $e^{-ts}$ leaves $\sg$ unchanged.

It remains to show that $Z_0-Z_{-1}$ is nonconstant. Choose $0<r_0<1$ with $\PP(R_{-1}<r_0)>0$ and disjoint nonnegative nonzero smooth bumps $f,g$ supported strictly in the interior of the unit window where $r_0<|z|<1$. The two variables are functions of the field inside the unit window since the exterior radial level is positive. Every fixed shift $u=tf+vg$ gives an equivalent law there by the ordinary pinned GFF description and zero trace on the pin. If the difference were deterministic, it would remain the same for every rational $(t,v)$ on a common event of probability one. On $\{R_{-1}<r_0\}$ the level stays strictly above $-1$ throughout $[r_0,1]$ with a positive margin. Small shifts preserve the smaller radius and its entire field. The unit circle and the exterior do not change, so $R_0$ stays one. Hence $Z_0$ must be constant along all sufficiently small shifts by continuity.

Write $A_u,D_u$ for the mass and its $q$ derivative at one on the unit window after the shift. They admit smooth versions in $(t,v)$. On the compact supports expand $e^{\gamma q u}-1$ and apply the coefficient bound in Lemma~\ref{thinlayer}. The factorials give locally absolutely summable series with their derivatives by Tonelli, and the versions agree at every rational shift on a common event. Since $fg=0$, the difference from the unshifted integral is a sum of a function of $t$ and a function of $v$. Thus $\partial_t\partial_v A_u=\partial_t\partial_v D_u=0$. Constancy would give $D_u=A_u(\log A_u-z_0)$ in a neighborhood of zero. Taking the mixed derivative at zero gives
\[
 0=\frac{\partial_t A_0\,\partial_v A_0}{A_0}
   =\frac{\gamma^2}{A_0}\left(\int f\dd M_\gamma^h\right)
                          \left(\int g\dd M_\gamma^h\right)>0 ,
\]
by full support on both open sets. This contradiction proves nonconstancy.

If $Z_n-c_n$ converged in probability to a finite variable, its successive differences would tend to zero in probability. With $D=Z_0-Z_{-1}$ and $d_n=c_{n+1}-c_n$, stationarity then gives $D-d_n\to0$ in probability. Along a subsequence this holds almost surely. A deterministic real sequence has at most one limit, so $D$ would be constant almost surely, a contradiction.
\end{proof}

Together with Proposition~\ref{compact}, this proves Theorem~\ref{mainref}.

\section{Scope and Further Questions}\label{questions}
We determine null sets for finite cut laws. Computing their densities, or transitions along a random exploration, remains open. The example after Corollary~\ref{twoareas} shows why one must track which areas each old boundary can reach. Uniform bounds along degenerating conformal structures also remain open.

Our bead comparison integrates over duration. What survives when both duration and length are fixed? The order of the bulk derivatives also remains open. Theorem~\ref{windowthm} allows for level averages or random centering on infinite surfaces. The estimates below are for each fixed complex parameter.

\paragraph{Formal Verification.}
The public Lean 4 file \texttt{Beyond.lean} checks the half-strip identity, the free-boundary margin, a conditional series criterion and a logarithmic identity. The field estimates and the coupling of ranked areas are analytic arguments. The public sources are at
\begin{center}\small
\url{https://github.com/DWuuuuuu/lqg-entropy-lean/tree/stage-10}.
\end{center}

\paragraph{Use of Generative AI.}
OpenAI Codex assisted in developing and checking arguments, comparing references, drafting the manuscript, creating the diagrams and preparing verification code.

\appendix
\setlength{\abovedisplayskip}{7pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 1pt}

\section{A Logarithmically Weighted Sobolev Endpoint}\label{sob}
Guo \cite[v1, \S9.3, p.~61, opening question before (131)]{Guo} asks the unweighted membership question at $|\Re z|=1/\sqrt2$. Display (131) gives a sufficient criterion for nonmembership. The factor $1/(2\pi)$ in that Fourier convention does not affect finiteness. That preprint was withdrawn. We acknowledge the question and the related use of barriers and smooth covariance comparisons, and use no theorem from that manuscript. At this transition \cite[Theorem 4]{JSV} with $d=1$ and $p=q=2$ gives local Sobolev regularity for $s<-|z|^2/2$. For purely imaginary chaos, Bonnefont, Rajam\"aki and Vargas \cite[Corollary 1.2]{BRV} proved nonmembership at the corresponding unweighted endpoint. For real chaos the correlation and Sobolev dimensions in \cite[(2.3)--(2.4)]{OV} locate the transition in the power. Here we determine the logarithmic correction for each fixed $z$ on $|\Re z|=1/\sqrt2$ in the second moment region. This is a weighted sum of squares, with no assertion of pointwise Fourier decay.

Let $X$ on $\mathbb T=\R/(2\pi\mathbb Z)$ have centered Gaussian law with covariance $-\log|e^{ix}-e^{iy}|$. Fix $z=\alpha+i\omega$ with $\alpha^2=1/2$, $u=|z|^2<1$. Write $M_z$ for the complex Wick chaos given by the test limit of $\exp\{z X_\delta-z^2\Var(X_\delta)/2\}$ as the mollification scale $\delta$ tends to zero. Use Lebesgue measure, $\widehat M(k)=\langle M,e^{-ik\cdot}\rangle$ and $\langle k\rangle=(1+k^2)^{1/2}$.

\begin{theorem}\label{endpoint} Almost surely, simultaneously for all $\zeta\in\R$,
\[
 \sum_{k\in\mathbb Z}\langle k\rangle^{-u}
 [\log(e+|k|)]^\zeta|\widehat M_z(k)|^2<\infty
 \quad\Longleftrightarrow\quad \zeta<-1/2.
\]
In particular $M_z\notin H^{-u/2}$. The event of probability one may depend on $z$. There is no assertion about a supremum over Fourier modes or parameters.
\end{theorem}
\begin{proof}
\textbf{Equivalent positive series.}
Take $\varphi\in C^\infty_c(-1/2,1/2)$ even, nonnegative and of integral one. Periodize $\varphi_\rho(x)=\rho^{-1}\varphi(x/\rho)$. Let $\rho_n=2^{-n}$, $t_n=n\log 2$ and
\[
 A_n(M)=\rho_n^u\|\varphi_{\rho_n}*M\|_2^2,\quad n\ge2 .
\]
The displayed condition is equivalent to $\sum_{n\ge2}n^\zeta A_n(M_z)<\infty$. Indeed Parseval and Tonelli give the multiplier
$(2\pi)^{-1}\sum n^\zeta 2^{-nu}|\widehat\varphi(2^{-n}k)|^2$. Write $m=\lceil\log_2(2+|k|)\rceil$. A term at $m+C$ gives the lower bound by continuity at zero. For $n\ge m$ sum the geometric factor against a polynomial in $n-m$. For $2\le n<m$ use Schwartz decay of the squared transform of order $>u+1$, since the ratio $n^\zeta/m^\zeta$ grows at most polynomially in $m-n$. The finitely many small frequencies obey the same comparison.

Multiplication by a smooth function preserves finiteness. The ratio of square roots of the weights at $k,j$ grows at most polynomially in $|k-j|$, by the triangle inequality and the corresponding logarithmic bound. Apply Young's convolution inequality with rapidly decreasing Fourier coefficients. On a compact support where the multiplier has no zeros, use a cutoff times its reciprocal to reverse the implication.

The circle is parametrized by angle and convolution here uses unnormalized Lebesgue measure. We may take coordinates centered at the midpoint of each chart. A distribution supported inside the indicated short interval is extended by zero to the rest of the circle. For any smooth cutoff $g$ supported in $(-1/4,1/4)$ we bound the expected level mass on a common high-probability event. For the lower estimate we choose $g=1$ on a neighborhood of a nondegenerate closed interval $J\subset(-1/4,1/4)$ and show that $\sqrt n A_n(gM_z)$ stays away from zero in probability. A deterministic summability argument needs no independence between levels.

\par\smallskip\noindent\textbf{Factorization at a single center.}
On $\HH$ take a free field $h$ pinned by average zero on the unit semicircle. With $l(z)=\log(1\vee |z|)$ its covariance is
\begin{equation}\label{pin}
 -\log|z-w|-\log|z-\bar w|+2l(z)+2l(w).
\end{equation}
In this appendix $\Pr$ and $\PP$ both denote probability under the field law unless another law is specified. For the local argument use the trace $X=h/\sqrt2$ on $(-1,1)$. Its covariance is $\log(1/|x-y|)$ there. The trace on smooth tests exists by approximation from the interior and integrability of the logarithm. For a smooth nonnegative compactly supported mollifier of mass one the mixed second moment of Wick densities, conjugating the second, is
$\exp\{u\cov(X_\delta(x),X_{\delta'}(y))\}$. Off the diagonal it converges and is bounded by $C|x-y|^{-u}$. For the bound split at twice the larger support radius and rescale nearby pairs, using integrability of the positive log singularity. Thus $u<1$ gives a common $L^2$ limit on tests. With compact cutoffs it also gives $L^2(\PP;H^{-1})$ convergence by uniform bounds on each Fourier mode and summability of $\langle k\rangle^{-2}$. The same proof works on the circle. Fourier truncations give that same circle limit since partial summation yields $\sum_{k\le N}\cos(kt)/k\le\log(1/|t|)+C$ for $0<|t|\le\pi$ (split at $1/|t|$), also giving the mixed bound after mollification.

\par\smallskip\noindent\textbf{Exact law and measurability.}
Let $h_\rho(x)$ denote the semicircle average centered at $x$ of radius $\rho$. For $|x|\le1/2$, $n\ge2$, let $R_n(x)=h_{\rho_n}(x)/\sqrt2$ and $G_n(x)=\alpha R_n(x)$. At fixed $x$ the $R_n$ are Brownian samples at times $t_n$. The residual $X(x+\rho_n y)-R_n(x)$ on $|y|<1$ has the same log law for every $x,n$ and is independent of the path $(R_k(x))_{2\le k\le n}$. Indeed, averaging the logarithmic kernel gives covariance $t_k$ with each earlier average, canceled exactly by subtraction.

For $g\in C_c^\infty(-1/4,1/4)$ use the local chaos as a distribution in an angular chart. At contributing centers Wick factorization gives
\begin{equation}\label{fac}
 \rho_n^u|\varphi_{\rho_n}*(gM_z)(x)|^2
      = e^{2G_n(x)-t_n}|U^g_{n,x}|^2.
\end{equation}
Here $U^g_{n,x}$ pairs the residual Wick chaos with $\varphi(y)g(x+\rho_n y)$. The exponent uses $u+\Re(z^2)=2\alpha^2=1$. To justify the identity, mollify inside the chart at scale $\delta$, then rescale the mollifier to $\delta/\rho_n$ and pass to the test limit. A measurable version of $U^g_{n,x}$ is obtained by dividing the convolution by the nonzero complex radial exponential before taking absolute values. This gives the stated joint law at each fixed center, sufficient for Tonelli. For the smooth $g$ under consideration the convolution is supported on $|x|<1/2$. In the rescaled real coordinate $\theta$, the residual second moment is at most
\[
 \|g\|_\infty^2\int\!\!\int
   \varphi(\theta)\varphi(\theta')|\theta-\theta'|^{-u}
   \dd\theta\dd\theta'<\infty .
\]
The laws and independence used here are at fixed $x,n$. For example the radial factor before taking absolute values is $\exp\{z R_n(x)-z^2t_n/2\}$, so division gives a jointly measurable residual using continuous semicircle averages and smooth convolutions. On a smaller interval where $g=1$ with a margin and $n$ large, it has a fixed law $U$ with $\EE U=1$. No independence across centers is used.

\par\smallskip\noindent\textbf{A complex pairing has no atom at zero.}
For the residual log field on $(-1,1)$ choose independent standard Gaussian coordinates $\xi_j$ by orthonormalizing a countable dense system of smooth compact tests in its Gaussian space. Discard null directions. Put $a_j(y)=\EE[X(y)\xi_j]$ in distributional notation. These functions are smooth on the support of $\varphi$, since convolution of the logarithm with a test function is smooth there. The coordinates generate the residual field, up to completion, by density in the Gaussian Hilbert space. Here $X$ denotes a copy of the rescaled residual. After subtracting the first $m$ coordinates the residual covariance differs by the smooth kernel $\sum_{j\le m}a_j(x)a_j(y)$ with a minus sign. Its chaos $M_z^{>m}$ exists by the same $H^{-1}$ argument and is measurable in the tail coordinates. The finite factor converges smoothly under mollification, so
\[
 U=\left\langle M_z^{>m},\,
  \varphi\exp\left\{z\sum_{j\le m}a_j\xi_j
                 -\tfrac{z^2}{2}\sum_{j\le m}a_j^2\right\}\right\rangle .
\]
For almost every tail this pairing is entire in the finite vector because the test depends analytically in $H^1$ on compact parameter sets. Its restriction to real coordinates either vanishes identically or has Gaussian-null zero set by real analyticity of the squared modulus. Hence the event $U=0$ agrees modulo null sets with a tail-coordinate event for each $m$. In particular the event is independent of the first $m$ coordinates for every $m$. A monotone class argument gives independence from the entire coordinate sigma-field, hence probability zero or one. The mean excludes one.

\par\smallskip\noindent\textbf{A barrier at every center, including those off the grid.}
For $K\ge1$ define $\mathcal A_K$ by $G_k(x)\le t_k+K+C_0\log(k+2)$ for every $k\ge2$ and $|x|\le1/2$. Then $\PP(\mathcal A_K^c)\le C e^{-cK}$ for a fixed $C_0>2$.

Indeed averaging one semicircle first expresses the covariance difference from the variance as an angular average of $\log(1\vee|e^{i\vartheta}+(x-y)/\rho_k|)$ times $\alpha^2$. This gives increment variance $\le C|x-y|/\rho_k$ and a continuous version by Gaussian moments. At mesh $\rho_k(k+2)^{-3}$ there are $O(e^{t_k}(k+2)^3)$ grid points. The tail above $t_k+K/2+C_0\log(k+2)$ is at most $e^{-t_k-K}(k+2)^{-2C_0}$ per point. Choose the initial grid by subdividing the unit interval into $\lceil e^{t_k}(k+2)^3\rceil$ equal pieces, and bisect successively. At refinement $j\ge1$ join each point to its parent, allowing $c_0 K2^{-j/4}$ with sum $\le K/2$. The union bound for these increments is at most
\[
 C\sum_{k\ge2,j\ge1} e^{t_k}(k+2)^3 2^j
           \exp[-cK^2(k+2)^3 2^{j/2}]\le C'e^{-c'K^2}.
\]
Continuity proves the claim. Splitting at distance $2\rho_n$ in the same angular average also gives the uniform estimate
\[
 \cov(2G_n(x),2G_n(y))=2\log(1/(|x-y|\vee\rho_n))+O(1).
\]

\par\smallskip\noindent\textbf{Survival without a spare logarithm.}
At a fixed center, tilting by $e^{2G_n-t_n}$ gives $B_k=G_k-t_k$ the law of a centered Brownian motion of variance rate $1/2$ at $t_k$, $2\le k\le n$. Use a separate centered Brownian motion under an auxiliary law with probability and expectation $\Pr_B,\EE_B$, extending just this finite-dimensional law to all $k$. The tilt at level $n$ need only be identified up to $n$. Let $\tau$ be the first $k\ge2$ at which $B_k>b_k=K+C_0\log(k+2)$. We show
\begin{equation}\label{surv}
 \Pr_B(\tau>n)\le C(1+K)^2/\sqrt n.
\end{equation}
First consider survival at the sampled times under a constant height $b$ above a starting value $y\le b$. For $N$ intervals, the Brownian bridges around the linear interpolants are independent of the grid. Each bridge has upper tail bounded by $C e^{-cD^2}$ at height $D$, uniformly since the time lengths are at most $2\log2$ (including the first step from zero). Choose $D=C'\sqrt{\log(N+2)}$ so with probability at least $1/2$ all bridges stay below $D$. Grid survival then implies continuous survival below $b+D$ on this event. Reflection bounds the grid probability by $C(b-y+D)/\sqrt N$.

Taking $b=b_n$ from zero gives $\Pr_B(\tau>n)\le C(K+\log(n+2))/\sqrt n$. Thus $\tau<\infty$ almost surely and tail summation gives $\EE_B\log(\tau+2)\le C(1+K)$. Given the previous value on survival, the threshold for the next centered Gaussian increment is $y\ge0$. Its conditional excess above $y$ has tail at $s>0$ at most $e^{-s^2/(2\sigma^2)}$ by translating its density, with variance $\sigma^2$ bounded. This includes the first step. Therefore $\EE_B B_\tau\le C(1+K)$. Stopping at $\tau\wedge m$ gives
\[
 \EE_B[-B_m\one_{\{\tau>m\}}]=\EE_B[B_\tau\one_{\{\tau\le m\}}]\le C(1+K).
\]
For $m=\lfloor n/2\rfloor\ge2$ start the constant-height estimate from $B_m$ on survival. Integrating, the numerator above $1/\sqrt n$ is bounded by
$C[(K+\log(n+2))\Pr_B(\tau>m)+1+K]$. The crude bound proves \eqref{surv}, since $\sup_{n\ge4}(1+\log(n+2))^2/\sqrt n<\infty$. Increase the constant to handle the first two values.

\par\smallskip\noindent\textbf{A lower quantile for the radial mass.}
Fix $J$ and $g$ as above with $g=1$ in a neighborhood of $J$. Put $V_n=\sqrt n\int_J e^{2G_n-t_n}\dd x$. We prove $\lim_{b\downarrow0}\limsup_n\Pr(V_n\le b)=0$. Take a smooth nonnegative test $\psi\le1$ supported strictly inside $J$ and equal to one on a shorter interval. Use the same unit-mass mollifier, $X_\rho=\varphi_\rho*X$, and put
\[
 W_n=\sqrt n\int \psi(x)
      e^{\sqrt2 X_{\rho_n}(x)-\Var X_{\rho_n}(x)}\dd x .
\]
Choose $\sigma^2$ at least the supremum of the covariance difference of $2G_n$ minus $\sqrt2 X_{\rho_n}$ on $J^2$. The difference is uniformly bounded by integration of the log kernel at separations below $2\rho_n$ and direct comparison above that scale. For an independent $N\sim N(0,\sigma^2)$, restricting by $\psi$ increases the Laplace transform. Kahane's convex comparison \cite[Lemma 16]{DRSV} with base measure $\sqrt n\,\psi(x)\dd x$ and convex function $x\mapsto e^{-sx}$ then gives
\[
 \EE e^{-sV_n}\le \EE\exp\{-s e^{N-\sigma^2/2}W_n\}.
\]
In dimension one the critical parameter for the trace is $\sqrt2$, the covariance remainder on a slightly larger interval is zero and $\sqrt{\log(1/\rho_n)}=\sqrt{\log 2}\sqrt n$. By \cite[Theorem 2.5, (2.31)]{Powell}, in the derivative normalization there, $W_n\to\sqrt{2/(\pi\log 2)}\,\mu'(\psi)$ in probability, with $\mu'$ the critical derivative measure. This limit is positive almost surely by \cite[Theorem 2.11]{Powell} on the smaller interval. The independent lognormal factor preserves positivity. The sign of $\alpha$ disappears from the covariance. We need no critical convergence theorem for the semicircle averages. Use $\Pr(V_n\le1/s)\le e\,\EE e^{-sV_n}$, then let $s\to\infty$ after the limit superior in $n$.

\par\smallskip\noindent\textbf{Summability and passage to the circle.}
Write $A_n=A_n(gM_z)$. Retain from $\mathcal A_K$ only the path event at the integration center. Equation \eqref{fac}, independence of the residual from this path, and \eqref{surv} give
\[
 \EE[\one_{\mathcal A_K}\sqrt n A_n]\le C_g(1+K)^2 .
\]
For the reverse estimate take $g=1$ near $J$ and $n$ large. The part $V_n^{\rm bad}$ of $V_n$ where $|U^g_{n,x}|\le c$ satisfies
\[
 \EE[\one_{\mathcal A_K} V_n^{\rm bad}]\le C_J(1+K)^2\Pr(|U|\le c),
 \qquad \sqrt n A_n\ge c^2(V_n-V_n^{\rm bad}).
\]
Choose $K$ for small barrier failure, then $b>0$ for small $\limsup\Pr(V_n\le 2b)$, then $c>0$ so Markov bounds $\Pr(\mathcal A_K,V_n^{\rm bad}>b)$ by the same tolerance. Indeed for $b,c>0$, writing $X_n=\sqrt n A_n$,
\[
 \Pr(X_n\le c^2 b)\le
 \Pr(\mathcal A_K^c)+\Pr(V_n\le 2b)+
 C_J(1+K)^2\Pr(|U|\le c)/b .
\]
On the complement of these three bad events the retained radial mass exceeds $b$. This argument uses no conditioning on the global barrier when invoking independence. Only the earlier radial past at the integration point enters that estimate. Consequently $X_n=\sqrt n A_n$ stays away from zero in probability in the sense that $\lim_{b\downarrow0}\limsup_n\Pr(X_n\le b)=0$.

\par\smallskip\noindent\textbf{A weighted criterion, one deterministic sequence at a time.}
For fixed $w_n\ge0$, if $\sum w_n<\infty$ then $\sum w_n X_n<\infty$ almost surely by Tonelli on $\mathcal A_K$ and the countable union over integral $K$. If $\sum w_n=\infty$ and $g=1$ on a neighborhood of $J$, the series is infinite almost surely. Otherwise all partial sums would be bounded by some $M$ on an event $E$ of positive probability. For some $c>0$ and all large $n$, $\Pr(E,X_n\ge c)\ge\Pr(E)/2$. Integrating the bounded sums on $E$ now contradicts divergence. Take $w_n=n^{\zeta-1/2}$. Equality diverges. A countable approach from below and monotonicity give the simultaneous assertion.

\par\smallskip\noindent\textbf{The change of covariance.}
On a small angular interval the difference between the two covariances is smooth, including on the diagonal. Multiply it by symmetric product cutoffs inside the chart and extend periodically. Expand in a real orthonormal trigonometric basis. Polarizing each symmetric off-diagonal pair as a difference of squares, and separating diagonal signs, expresses the difference as $K_+-K_-$ with both kernels positive semidefinite. Coefficients decay faster than every polynomial, so the Gaussian series with their square-root amplitudes converge absolutely in every $C^m$ almost surely by the first moment bound.

If the difference is circle covariance minus local covariance, add an independent field of covariance $K_-$ on the circle side and one of covariance $K_+$ on the local side. The two sums have the same law on a neighborhood of the cutoff support, so all sufficiently small mollifications there, including their Wick subtractions, agree in law. Wick chaos then changes by multiplication by $\exp(zY-z^2\Var(Y)/2)$ for a smooth $Y$, as follows by mollification and local distributional convergence. This multiplier is smooth and nonvanishing. The multiplier bound at the beginning of this proof transfers finiteness or divergence for each localized chaos. A finite smooth partition proves global finiteness. One cutoff equal to one on an interval proves divergence by contradiction. \end{proof}

\clearpage
\section{Normalization and Relative Entropy}\label{pairsec}
Formally continuing the gap exponent of \cite{Triangle} to $\gamma=W=1$ gives $(W-2)(W+2-\kappa)/(4\kappa)=-1/2$. This motivates the following separate pinned experiment. Take $h,l$ as in \eqref{pin}, $\chi=1/4$ and
$\nu_h(\dd x)=\lim_{\epsilon\downarrow0}\epsilon^\chi e^{h_\epsilon(x)/2}\dd x$.
Consider the one-root length $\mu=e^{(\beta-2Q)l/2}\nu_h$ under the pinned law, with $\beta=2$, $Q=5/2$. Use $m$ equal to its normalization on a fixed nondegenerate compact interval or on all of $\R$. Fix a positive finite scale $L_0$, for instance the length of the interval or the distance between the quartiles of $m$. Write $d=|x-y|/L_0$ and
\[
 w_\zeta=d^{-1/2}[\log(e+1/d)]^\zeta,\qquad Z=m^{\otimes2}(w_\zeta).
\]
Set $w_\zeta=0$ on the diagonal, a null set for $m^{\otimes2}$ since the subcritical length is diffuse and has full support \cite{RV}. With a covariant $L_0$ the weighting rule commutes with positive affine pushforwards of $m$. This concerns the given measure, without assuming affine invariance of the pinned field law. Any two positive finite scales give comparable kernels for each sample.
\begin{theorem}\label{pair} Almost surely $Z<\infty$ exactly for $\zeta<-1/2$. When the pair law exists, its KL cost against $m^{\otimes2}$ is finite exactly for $\zeta<-3/2$. In particular the unmodified integral at $\zeta=0$ diverges.
\end{theorem}
The pair law is $w_\zeta m^{\otimes2}/Z$ when $Z<\infty$. No probability on critical triangles is obtained by conditioning an infinite measure here.
\begin{proof}
\textbf{From squared norms to energies.}
On a central interval the boundary length at $\gamma=1$ is the real chaos for $X=h/\sqrt2$ at $z=1/\sqrt2$, so $u=1/2$. Indeed $h_\epsilon(x)$ has variance $2\log(1/\epsilon)$ there, and the Wick subtraction gives exactly $\epsilon^{1/4}$. The semicircle and convolution cutoffs agree in the limit by the mixed second moment argument above, averaging the semicircle first. For nonnegative smooth $g$ supported in the central chart, Tonelli and evenness of $\varphi$ give the kernel of $\sum n^\zeta A_n(g\nu_h)$ against $(g\nu_h)^{\otimes2}$ at small separations,
\[
 \sum_{n\ge2}n^\zeta 2^{n/2}(\varphi*\varphi)(2^n(x-y)).
\]
For $m_0=\lfloor\log_2(1/|x-y|)\rfloor$ large, only levels up to $m_0$ contribute by support. Their sum is $O(2^{m_0/2}m_0^\zeta)$ by geometric summation. The term at $m_0-C$ gives a matching lower bound for fixed large $C$, since $(\varphi*\varphi)(0)>0$. Thus the kernel is comparable to $w_\zeta$ near the diagonal. Bound an interval from above by a larger cutoff and from below by one with a plateau strictly inside it. The local proof of Theorem~\ref{endpoint} gives the threshold, including divergence at equality.

For $\zeta<-1/2$ the upper sum has all moments of order $v\in(0,1)$. Indeed the probability that it exceeds $t\ge2$ is bounded by
$Ce^{-cK}+C_\zeta(1+K)^2/t$ by the common barrier and Markov's inequality on that event. Take $K$ a sufficiently large multiple of $\log t$ and integrate the tail. The contribution away from the diagonal is bounded by a constant times the squared interval mass, which has finite expectation by $u<1$.

\par\smallskip\noindent\textbf{Removing the compact restriction.}
Given a compact interval choose a deterministic $R>1$ so its dilation by $1/R$ lies strictly in $(-1/4,1/4)$. By \eqref{pin}, $h^*(z)=h(Rz)-h_R(0)$ has the pinned field law, and the pullback of $\nu_h$ under $x\mapsto Rx$ is $R^{1+\chi}e^{h_R(0)/2}\nu_{h^*}$. The one-root weight is bounded above and below by positive constants on the compact. The kernel changes by comparable factors. H\"older's inequality transfers a small positive moment of the unnormalized energy without requiring independence.

For $j=0,1,\ldots$ let $J_0=\{1\le |x|\le e^2\}$, $J_j=e^jJ_0$ and $\mathcal B_j=h_{e^j}(0)/\sqrt2$. By averaging \eqref{pin}, $h_{e^j}(0)$ has variance $2j$ and covariance $2j$ with $h(e^j z)$ for $|z|>1$. Thus the repinned exterior field is independent of the average, first on test functions and then on the length obtained by compact exhaustion. Deterministic endpoints have zero mass. Since $l(e^j x)=j+l(x)$ on $J_0$, the pullback of $\mu|_{J_j}$ by $x\mapsto e^j x$ has the law
\[
 e^{\sqrt{2\chi}\mathcal B_j-bj}\mu^*,\quad
 b=(2Q-\beta)/2-(1+\chi)=1/4,
\]
where $\mathcal B_j\sim N(0,j)$ and $\mu^*$ is independent of it with law $\mu|_{J_0}$. For a small $v>0$ the moment of the scalar to power $v$ is $e^{(\chi v^2-bv)j}$. It follows by subadditivity and the compact estimate that $\mu(\R)<\infty$ almost surely. The scalar to power $2v$ has expectation $e^{(4\chi v^2-2bv)j}$.

Fix $\zeta<-1/2$ and $L_0=1$. If $|x-y|<1$ and $\max(|x|,|y|)>3$, both points are in $J_j$ for $j=\lfloor\log\min(|x|,|y|)\rfloor$, since the ratio of their absolute values is less than $e$. At rescaled distance $r$ with $e^jr<1$,
$\log(e+1/r)\le j+\log(e+e^{-j}/r)$.
Since $\zeta<0$, the new kernel is bounded by $e^{-j/2}(1+j)^{|\zeta|}$ times the unit kernel. Take $0<v<\min(1,b/(2\chi))$ below the available compact energy moment. The expected $v$th power of the contribution on $J_j^2$ from these pairs is at most
\[
 C_{\zeta,v}e^{(4\chi v^2-2bv-v/2)j}(1+j)^{v|\zeta|}.
\]
This is summable. Subadditivity suffices even though different annuli overlap. Distances at least one cost at most a constant times $\mu(\R)^2$. This proves the upper bound globally, and divergence is local on any nondegenerate interval. Full support gives $Z>0$. Since $L=\log(e+1/d)\ge1$ off the diagonal, finiteness at a countable sequence increasing to $-1/2$ and divergence at $-1/2$ give the assertion for all exponents on one event. Scale comparison on this event allows even a sample-dependent $L_0$.

\par\smallskip\noindent\textbf{One more logarithm.}
Let $Z<\infty$, $f=w_\zeta/Z$ and $L=0$ on the diagonal. Then $fL=w_{\zeta+1}/Z$ and $\log f/L\to1/2$ as $d\downarrow0$. Away from zero both $fL$ and $f\log f$ are bounded, including at infinity since $x\log x\to0$ as $x\downarrow0$. Hence for some finite constant $C$ depending on the sample and exponent,
\[
 \tfrac14 fL-C\ \le\ |f\log f|\ \le\ fL+C.
\]
The negative part of $f\log f$ is bounded by $1/e$. Thus $\KL(fm^{\otimes2}\Vert m^{\otimes2})=\int f\log f\dd m^{\otimes2}$ is finite exactly when $m^{\otimes2}(w_{\zeta+1})<\infty$, that is, $\zeta<-3/2$.
\end{proof}

This also proves Theorem~\ref{mainpair}. Table~\ref{tab:pair} records both endpoints.

\par\smallskip\noindent\textbf{Moments of the log likelihood.}
Under the pair law $\Pi_\zeta=fm^{\otimes2}$, for every $s>0$,
\[
 \EE_{\Pi_\zeta}|\log f|^s<\infty
    \quad\Longleftrightarrow\quad \zeta+s<-1/2 .
\]
Indeed $f|\log f|^s$ is comparable to $w_{\zeta+s}$ near zero and bounded on $d\ge\epsilon$ for every $\epsilon>0$, since $x|\log x|^s\to0$ as $x\downarrow0$. For $p>1$ the ratio $f^p/w_{-1/2}$ tends to infinity as $d\downarrow0$. By local divergence at equality, $f\notin L^p(m^{\otimes2})$ even when its relative entropy is finite.

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Logarithmic power & Pair normalization & Relative entropy\\
\midrule
$\zeta<-3/2$ & Finite & Finite\\
$-3/2\le\zeta<-1/2$ & Finite & Infinite\\
$\zeta\ge-1/2$ & Infinite & No pair probability\\
\bottomrule
\end{tabular}
\caption{The log likelihood costs one additional power of the logarithm.}\label{tab:pair}
\end{table}

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{ACSW}
\small\fontsize{9.8}{11.45}\selectfont\raggedright\setlength{\itemsep}{1.2pt}\setlength{\parsep}{0pt}
\bibitem[ACSW]{ACSW}
M.~Ang, G.~Cai, X.~Sun and B.~Wu.
\emph{Integrability of conformal loop ensemble. Imaginary DOZZ formula and beyond}.
\arx{2107.01788}.

\bibitem[AHS]{AHS}
M.~Ang, N.~Holden and X.~Sun.
\emph{Conformal welding of quantum disks}. \arx{2009.08389}.

\bibitem[APP]{Archer}
E.~Archer, I.~M.~Park and J.~Pillow. \emph{Bayesian entropy estimation for countable discrete distributions}. \arx{1302.0328}.

\bibitem[ARS]{Ann}
M.~Ang, G.~R\'emy and X.~Sun. \emph{The moduli of annuli in random conformal geometry}. \arx{2203.12398}.

\bibitem[BRV]{BRV}
B.~Bonnefont, H.~Rajam\"aki and V.~Vargas. \emph{Fourier dimension of imaginary Gaussian multiplicative chaos}. \arx{2512.19441}.

\bibitem[DGM]{DGM}
R.~Dong, C.~Goldschmidt and J.~B.~Martin. \emph{Coagulation--fragmentation duality, Poisson--Dirichlet distributions and random recursive trees}. \arx{math/0507591}.

\bibitem[DMS]{DMS}
B.~Duplantier, J.~Miller and S.~Sheffield. \emph{Liouville quantum gravity as a mating of trees}. \arx{1409.7055}.
\bibitem[DRSV]{DRSV}
B.~Duplantier, R.~Rhodes, S.~Sheffield and V.~Vargas. \emph{Renormalization of Critical Gaussian Multiplicative Chaos and KPZ Formula}. \arx{1212.0529}.

\bibitem[FK]{FK}
T.~S.~Ferguson and M.~J.~Klass. \href{https://doi.org/10.1214/aoms/1177692395}{\emph{A representation of independent increment processes without Gaussian components}}. Ann. Math. Statist. \textbf{43} (1972), 1634--1643.

\bibitem[G]{Guo}
F.~Guo. \emph{The Fourier dimension conjecture for complex Gaussian multiplicative chaos on the circle}. \arx{2611.15733}, withdrawn 16 November 2026.

\bibitem[HL]{HL}
N.~Holden and M.~Lehmkuehler.
\emph{Liouville quantum gravity weighted by conformal loop ensemble nesting statistics}.
\arx{2204.09905}.

\bibitem[Ja]{James}
L.~F.~James. \emph{Stick-breaking PG$(\alpha,\zeta)$-Generalized Gamma Processes}. \arx{1308.6570}.

\bibitem[J]{Jego}
A.~Jego. \emph{Derivatives of Gaussian multiplicative chaos}. \arx{2601.19614}.

\bibitem[JSV]{JSV}
J.~Junnila, E.~Saksman and L.~Viitasaari. \emph{On the regularity of complex multiplicative chaos}. \arx{1905.12027}.

\bibitem[LRV]{LRV}
H.~Lacoin, R.~Rhodes and V.~Vargas.
\emph{Path integral for quantum Mabuchi K-energy}. \arx{1807.01758}.

\bibitem[OV]{OV}
M.-A.~Orsoni and W.~Verreault. \emph{Fourier decay of Gaussian multiplicative chaos and boundary geometry}. \arx{2609.11761}.

\bibitem[Pi]{Pitman}
J.~Pitman. \emph{Poisson--Kingman partitions}. \arx{math/0210396}.

\bibitem[Po]{Powell}
E.~Powell. \emph{Critical Gaussian multiplicative chaos. A review}. \arx{2006.13767}.

\bibitem[R]{Remy}
G.~R\'emy. \emph{Liouville quantum gravity on the annulus}. \arx{1711.06547}.

\bibitem[RV]{RV}
R.~Rhodes and V.~Vargas.
\emph{Gaussian multiplicative chaos and applications. A review}.
Probability Surveys \textbf{11} (2014), 315--392.
\arx{1305.6221}.

\bibitem[SW]{SS}
S.~Sheffield and M.~Wang.
\emph{Field-measure correspondence in Liouville quantum gravity almost surely commutes with all conformal maps simultaneously}.
\arx{1605.06171}.

\bibitem[Wu1]{Wu}
D.~Wu. \emph{The SLE Bubble Measure via Conformal Welding of Quantum Surfaces}. \arx{2302.13992}.

\bibitem[Wu2]{Thesis}
D.~Wu. \emph{Topics in Random Conformal Geometry: SLE Bubble Measures, Conformal Weldings of Liouville Quantum Gravity Surfaces, and Applications}. Ph.D. thesis, University of Pennsylvania, 2023. Research revision (2026), \arx{2612.21438}.

\bibitem[Wu3]{Disk}
D.~Wu. \emph{Entropy of Nested Loops on Quantum Disks and Random Planar Maps}. Preprint, 2026.

\bibitem[Wu4]{Triangle}
D.~Wu. \emph{Entropy and the Recovery of Corners in Liouville Quantum Triangles}. Hexagon preprint (2026), \href{https://hexagonmath.org/2612.08717v1}{hexagon:2612.08717v1}.
\end{thebibliography}
\end{document}